\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.3in,textheight=9.05in,
  hcentering,top=0.95in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,booktabs}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={A 3/2-Power Transition Threshold in H2 for Three-Dimensional Forced Kolmogorov Flow and Matching Bilinear Obstructions},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Three-dimensional Navier-Stokes equations, forced Kolmogorov flow, enhanced dissipation, transition threshold, nonlinear stability, bilinear obstruction},
  pdfkeywords={3D forced Kolmogorov flow, transition threshold, enhanced dissipation, nonlinear stability, Navier-Stokes equations, positive commutator, complex contour deformation, bilinear obstruction}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Proj}{\mathbb{P}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fs}{\mathfrak{s}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cZ}{\mathcal{Z}}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\csch}{csch}
\newcommand{\pv}{\operatorname{p.v.}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{-1.8em}
    \parbox{0.96\linewidth}{\centering\Large\bfseries\@title\par}\par
    \vspace{0.7em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{0.35em}
    \@date
  \end{center}}
\makeatother

\title{A \texorpdfstring{$\nu^{3/2}$}{3/2-Power} Transition Threshold in \texorpdfstring{$H^2$}{H2} for Three-Dimensional\\ Forced Kolmogorov Flow and Matching Bilinear Obstructions}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-03}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We prove that the stationary three-dimensional forced Kolmogorov flow $(\cos y, 0, 0)$ on $\T_{2\pi/\alpha}\times\T_{2\pi}\times\T_{2\pi/\beta}$ with fixed aspect ratios $\alpha > 1$ and $\beta > 0$ is globally nonlinearly stable in $H^2$ for all real solenoidal perturbations satisfying $\|u_0\|_{H^2} \le c\,\nu^{3/2}$ with unrestricted streamwise mean. Nonzero streamwise modes decay at the enhanced rate $d\sqrt{\nu}$, while the roll and streak obey $\|m(t)\|_{H^2} + \nu\|s(t)\|_{H^2} \le K\|u_0\|_{H^2}$, with $\|u(t)\|_{H^1} \to 0$ whenever the total momentum vanishes. This lowers the sufficient $H^2$ threshold exponent from $7/4$ (Li, Wei, and Zhang, \emph{Comm.\ Pure Appl.\ Math.}\ 2020) to $3/2$, resolving an open problem of Wei and Zhang (ICM 2022) while allowing arbitrary fixed $\beta > 0$. The proof couples a physical-space hyperbolic-tangent commutator on $[0,\nu^{-7/10}]$ with dyadic induction around a separately evolved analytic comparison mean, applying complex $y$-contour deformation and critical-layer cancellation solely to the linear comparison flow. We also derive the exact transverse-momentum transient and sharp localized streak-to-wave bilinear norms: $\nu^{-(7-j)/4}$ for independent time origins versus $\nu^{-(4-j)/4}$ for synchronized origins ($j=0,1,2$), without claiming nonlinear optimality of $3/2$.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

In three-dimensional viscous shear flows at small viscosity $\nu > 0$, nonlinear transition is governed by the interaction between two widely separated timescales: nonzero streamwise waves damp on an enhanced timescale much shorter than $\nu^{-1}$, whereas streamwise-independent rolls amplify streamwise streaks by lift-up over the viscous horizon $t \sim \nu^{-1}$. For the three-dimensional forced Kolmogorov flow $(\cos y, 0, 0)$ on a narrow periodic box, the vanishing of the background shear $\sin y$ along the critical lines $y \in \{0, \pi\}$ produces a second structural difficulty: wave dissipation weakens quadratically near those lines, and streak advection across the critical layer couples the horizontal vorticity back into the vertical velocity.

To see the scale competition before setting up the full analysis, consider a streamwise-independent roll $m = (m_2, m_3)$ of initial $H^2$ size $\varepsilon$ and a passive streamwise wave $w$ localized in a critical layer of width $\delta = \nu^{1/4}$ around $y = 0$. Over the viscous timescale $t \sim \nu^{-1}$, lift-up amplifies the streak $s$ to size $\varepsilon/\nu$, while enhanced dissipation damps waves at the sharp rate $O(\sqrt{\nu})$. If the streak-to-wave bilinear channel is estimated by inserting the late $O(\varepsilon/\nu)$ streak maximum uniformly at all times---equivalent to letting the roll and wave carry independent time origins---then a critical-layer wave packet of duration $\delta^{-2} = \nu^{-1/2}$ generates a vertical-velocity forcing of size $\nu^{-1/2}\cdot \nu^{-1}\cdot \delta^{-1} = \nu^{-7/4}$ in the undifferentiated wave energy, precisely matching the $H^2$ threshold exponent $7/4$ of Li, Wei, and Zhang~\cite{LWZ20}. By contrast, when the initial perturbation enters both channels at the same time $t = 0$, the streak grows linearly on early timescales and vanishes near $\sin y = 0$ up to a diffusive scale $\sqrt{\nu t}$; the localized bilinear norm drops to $\nu^{-1}$. Exploiting this timescale separation in the full nonlinear problem requires controlling the waves through $[0, T_*]$ ($T_* = \nu^{-7/10}$) in physical coordinates before the streak reaches size $\varepsilon/\nu$, and thereafter linearizing on each dyadic interval $[T, 2T]$ around a separately evolved analytic comparison mean so that complex contour deformation in $y$ can absorb the fully grown $O(\varepsilon/\nu)$ streak without assuming analyticity of the nonlinear data.

The purpose of this paper is twofold: first, to execute this two-regime closure and prove global nonlinear stability in $H^2$ down to $\|u_0\|_{H^2} \le c\,\nu^{3/2}$ with unrestricted streamwise mean (Theorem~\ref{thm:main}); second, to analyze the exact transverse-momentum response and establish the sharp localized bilinear norms for both independent and synchronized time origins in Section~\ref{sec:obstruction}.

\subsection{Formulation and main results}\label{subsec:statement}

We equip the product of circles $\Omega = \T_{2\pi/\alpha}\times\T_{2\pi}\times\T_{2\pi/\beta}$ with normalized Lebesgue measure, using periods $2\pi/\alpha$, $2\pi$, $2\pi/\beta$ in order $x, y, z$, and abbreviate $C = \cos y$ and $S = \sin y$. The full velocity is $C e_1 + u$, the body force is $\nu C e_1$, and the perturbation equation is
\begin{equation}\label{eq:ns}
  u_t - \nu\Delta u + C\partial_x u - S u_2 e_1 + u\cdot\nabla u + \nabla p = 0,
  \qquad \divg u = 0.
\end{equation}
The mean in $x$ is denoted by a bar. Write $\bar u = (s, m_2, m_3)$, $m = (m_2, m_3)$, and $w = u - \bar u$. The pressure $p$ has spatial mean zero. We write $\|f\|_2$ for the $L^2(\Omega)$ norm, $\lesssim$ for an inequality with a constant independent of viscosity, frequency, time, and data, and $\asymp$ for two such inequalities. All unspecified positive constants in estimates may depend on $\alpha, \beta$. A small constant or a large constant chosen in the proof is independent of viscosity and data; constants in successive estimates may also depend on previously fixed numerical choices.

\begin{theorem}[Nonlinear stability at $\nu^{3/2}$]\label{thm:main}
Fix $\alpha > 1$ and $\beta > 0$. There exist constants $c, d, \nu_0 > 0$ and $K < \infty$ such that, for all $0 < \nu \le \nu_0$ and every real solenoidal initial datum $u(0) \in H^2(\Omega)$ satisfying $\varepsilon = \|u(0)\|_{H^2} \le c\,\nu^{3/2}$, equation~\eqref{eq:ns} has a unique global strong solution in $C_{\mathrm{loc}}([0,\infty);H^2) \cap L^2_{\mathrm{loc}}([0,\infty);H^3)$, with time derivative in $L^2_{\mathrm{loc}}([0,\infty);H^1)$, obeying
\begin{equation}\label{eq:main-bounds}
  \begin{split}
    \sup_{t\ge 0}\bigl(\|m(t)\|_{H^2} + \nu\|s(t)\|_{H^2}\bigr) &\le K\varepsilon, \\
    \sup_{t\ge 0}\exp(d\sqrt{\nu}\,t)\Bigl(\|w(t)\|_2 + \|w_2(t)\|_{H^2}
      + \nu^{3/4+1/300}\|w(t)\|_{H^2}\Bigr) &\le K\varepsilon.
  \end{split}
\end{equation}
The streamwise average $\bar u(0)$ is arbitrary. If the total perturbation momentum vanishes, $\int_\Omega u(0) = 0$, then $\|u(t)\|_{H^1} \to 0$ as $t \to \infty$.
\end{theorem}

The zero-momentum normalization is required for convergence even for exponents strictly larger than $1$. Indeed, the spatial integral of~\eqref{eq:ns} is conserved because the linear transport and lift terms together form a divergence. As computed in Section~\ref{subsec:momentum}, a constant transverse velocity $a$ shifts the background sinusoid by amplitude $|a|/\sqrt{\nu^2 + a^2}$ and produces an $O(a/\nu)$ streak transient at $t = \nu^{-1}$, explaining the $\nu^{-1}$ factor in the streak estimate of~\eqref{eq:main-bounds}.

In addition, Section~\ref{sec:obstruction} evaluates the sharp operator norm of the linearized streak-to-wave bilinear channel on critical-layer packets supported in $I_\delta = (\delta, 2\delta)$ ($\delta = \nu^{1/4}$): with independent time origins for the roll and wave, the localized norm from $H^2 \times H^j_y$ to $L^\infty_t L^2$ scales sharply as $\delta^{j-7} = \nu^{-(7-j)/4}$ for $j = 0, 1, 2$, whereas synchronizing the two evolutions at $t = 0$ lowers the norm to $\delta^{j-4} = \nu^{-(4-j)/4}$.

\subsection{Threshold comparison and relation to prior work}\label{subsec:comparison}

Theorem~\ref{thm:main} improves the sufficient $H^2$ initial-data exponent from $7/4$ to $3/2$ on the common fixed-amplitude boxes. Wei and Zhang explicitly raise this $7/4$-to-$3/2$ improvement for three-dimensional Kolmogorov flow in their ICM 2022 survey~\cite[p.~3914, item~4]{WZ22}. No claim of nonlinear optimality of the exponent $3/2$ is made here.

Quantitative nonlinear transition thresholds for high-Reynolds-number shear flows have been developed extensively for Couette flows in three dimensions~\cite{BGM17,BGM20,CWZ24} and finite two-dimensional channels~\cite{CLWZ20}, while enhanced dissipation for two-dimensional Kolmogorov flow was established via pseudospectral, hypocoercivity, and resolvent methods in~\cite{IMM19,WZ19,Wei21}. For three-dimensional forced Kolmogorov flow, Li, Wei, and Zhang~\cite[Theorem~1.2]{LWZ20} (see also the preprint version~\cite{LWZ20}, \texttt{arXiv:1801.05645v1}, Theorem~1.2) established global stability under the condition $\|u_0\|_{H^2} \le c_4 (\nu')^{5/2}|\gamma_{\mathrm{force}}|^{-3/4}$ without a zero-momentum hypothesis, where $\gamma_{\mathrm{force}}$ denotes the forcing amplitude in their variables and their horizontal periods are equal. For $\alpha = \beta$, rescaling $x' = \alpha x$, $y' = \alpha(y+\pi/2)$, $z' = \alpha z$, $t' = \alpha t$ without scaling velocity and dividing~\eqref{eq:ns} by $\alpha$ gives $k_f = 1/\alpha$, $\nu' = \alpha\nu$, and $\gamma_{\mathrm{force}} = \nu/\alpha = \nu' k_f^2$. Hence $(\nu')^{5/2}|\gamma_{\mathrm{force}}|^{-3/4} \asymp \nu^{5/2 - 3/4} = \nu^{7/4}$, while the $H^2$ norms differ only by fixed factors depending on $\alpha$. Theorem~\ref{thm:main} also removes the equal-horizontal-period restriction, allowing any fixed $\beta > 0$.

The transient bounds in~\eqref{eq:main-bounds} are specific to Theorem~\ref{thm:main}. In~\cite{LWZ20} (\texttt{arXiv:1801.05645v1}), the displayed full-velocity $H^2$ factor in Theorem~1.2 reads $|\gamma_{\mathrm{force}}|^{1/4}/\nu'$, whereas equation~(6.61) and the ensuing sum there yield $|\gamma_{\mathrm{force}}|/(\nu')^2$ after taking square roots; in our scaling these correspond to $\nu^{-3/4}$ and $\nu^{-1}$, respectively. Estimate~\eqref{eq:main-bounds} allows the $\nu^{-1}$ growth in the streak, as forced by the exact transverse drift in Section~\ref{subsec:momentum}. The exponent comparison $7/4 \to 3/2$ therefore concerns the sufficient initial-data size alone.

Two related directions should be distinguished. Rui Hao~\cite[Theorem~1.1]{Hao27} treats two-dimensional \emph{unforced} flow near the decaying profile $e^{-\nu t}(\cos y, 0)$ (also employing a symmetrized Jacobi operator and positive commutator on an odd subspace in~\cite[\S\S3.1--3.3]{Hao27}), exhibiting a normalized-decay sharpness threshold at exponent $1/3$ for $H^s$ vorticity ($s \ge 3$); that two-dimensional unforced problem and Theorem~\ref{thm:main} concern distinct equations and conclusions and are fully compatible. Similarly, $7/4$-to-$3/2$ threshold questions for three-dimensional plane Poiseuille flow in a no-slip channel involve wall boundary layers and a distinct background shear profile.

On the technical side, our active commutator in Section~\ref{sec:commutator} has a direct antecedent in Chen, Jia, Wei, and Zhang~\cite[\S5.1, (5.10)--(5.12)]{CJWZ25}, while the hyperbolic-tangent multiplier identity in Lemma~\ref{lem:multipliers} is modeled on Soffer's functional-calculus construction~\cite[Theorem~4.4]{Sof11}; both antecedents are detailed where they enter in Section~\ref{sec:commutator}.

\subsection{Outline of the proof}\label{subsec:outline}

The proof proceeds in two temporal regimes connected by a dyadic nonlinear induction:
\begin{enumerate}
\item On the initial interval $[0, T_*]$ with $T_* = \nu^{-7/10}$ (Sections~\ref{sec:commutator}--\ref{sec:early}), we work entirely in real physical variables using a bounded hyperbolic-tangent multiplier $M_*$ built from the positive commutator $[H, B]$. Because the streak grows only to $O(\varepsilon T_*) = O(\varepsilon\nu^{-7/10})$ during $[0, T_*]$, the physical-variable bootstrap closes at $\varepsilon \le c\,\nu^{3/2}$ and drives the nonzero streamwise modes down by an exponentially small factor $\exp(-d_0 \nu^{-1/5})$ by time $T_*$.
\item On each subsequent doubling interval $[T, 2T]$ ($T = 2^j T_*$, Sections~\ref{sec:comparison}--\ref{sec:induction}), we compare the full flow with a separately evolved mean started at $T/2$ with zero wave forcing thereafter. Standard parabolic smoothing makes this comparison mean analytic in $(y,z)$ with radius $c_3\sqrt{\tau}$ ($\tau = \min(\nu T, 1)$) on $[T, 2T]$. We apply a complex change of variable $Z_a(y)$ \emph{solely in the linear comparison problem} and undo it at both ends. Near $S = 0$, a local linear combination $r = \rho^{-1}(E + bJq)$ of the active and passive wave variables cancels the leading forcing by $w_2$ algebraically before any norm is taken, yielding uniform enhanced decay at rate $(c_5/2)\sqrt{\nu}$ even in the presence of an $O(\varepsilon/\nu)$ streak. Because the passive real-transport commutator retains the streamwise frequency $k$, it is absorbed by a weighted product of angular and viscous dissipation, while the moving-to-fixed norm conversion incurs only an algebraic factor $O(\nu^{-5/12})$. All polynomial losses across contour entry, departure, and real smoothing stay below $\nu^{-4}$, fitting comfortably inside the exponential decay $\exp(-d\nu^{-1/5})$ inherited from the preceding interval.
\end{enumerate}

\subsection{Elementary analytic conventions and local well-posedness}\label{subsec:conventions}

For real $j$, define the Sobolev norm $H^j$ via Fourier coefficients with weight $\langle\xi\rangle^j = (1 + |\xi|^2)^{j/2}$, where $\xi = (\alpha p, n, \beta r)$ with $p, n, r \in \Z$, and analogously on subproducts. Trigonometric polynomials are dense in every $H^j$, so the squared norm equals the sum of squared Fourier coefficients and powers of $|\xi|$ define equivalent norms on zero-mean fields. The Leray projection onto solenoidal fields is the identity at $\xi = 0$ and $I - \xi\xi^t/|\xi|^2$ for $\xi \ne 0$; it contracts every $H^j$ norm and its complementary component is a gradient by the same formula.

We record the elementary product inequalities used throughout. In dimension $D_0 \le 3$,
\[
  \|fg\|_2 \lesssim \|f\|_{H^a}\|g\|_{H^b},
  \qquad a, b \ge 0,\quad a + b > D_0/2.
\]
Indeed, the sum of $\langle j\rangle^{-2a}\langle i - j\rangle^{-2b}$ over $j$ is uniformly bounded by splitting into $|j| \le |i - j|$ and its complement, noting that a shell of radius $N$ and unit width contains $O((1+N)^{D_0-1})$ lattice points by disjoint boxes; Cauchy--Schwarz in each convolution followed by summation gives the bound. Absolute Fourier summation embeds $H^a$ into $L^\infty$ for $a > D_0/2$. Moving the weight on a product to either factor and using the triangle inequality for translates in $\ell^2$ yields the algebra property in those indices. All these proofs apply equally to absolute Fourier coefficients and to exponential weights $e^{r|\xi|}$ ($r \ge 0$) by submultiplicativity. Interpolation between Sobolev norms follows by H\"older's inequality on coefficients. We also use the anisotropic estimate
\begin{equation}\label{eq:aniso-prod}
  \|f\partial_j g\|_2 \lesssim (\|f\|_2 + \|\partial_j f\|_2)\|g\|_{H^2}.
\end{equation}
In the convolution proof the required kernel sum is bounded by
$\sum_{l_j} \langle i_j - l_j\rangle^{-2} \sum_{l_\perp} l_j^2(1 + l_j^2 + |l_\perp|^2)^{-2} \lesssim 1$
by the same shell count. The two-dimensional product inequality also controls the streamwise average $\overline{fg}$ by the full three-dimensional norms whenever $a + b > 1$, by pairing opposite $x$-modes and summing via Cauchy--Schwarz.

Scalar energy arguments below apply first to smooth data and pass to $H^2$ data by completion. On any interval of length at most $1$, the projected heat equation $v_t - \nu\Delta v = F$ maps $H^j$ initial data and $L^2 H^{j-1}$ forcing to $C H^j \cap L^2 H^{j+1}$ with operator norm $O(1 + \nu^{-1})$ for $0 < \nu \le 1$: multiply each Fourier equation by its conjugate times $\langle\xi\rangle^{2j}$, absorb half the diffusion via $2ab \le a^2 + b^2$, and integrate directly; tail bounds yield continuity and the integrating factor yields existence. For~\eqref{eq:ns}, the projected non-heat terms map the radius-$R$ ball of $C H^2$ into $C H^1$ with Lipschitz constant $K(1+R)$ by the product estimates and the product rule. On an interval of length $l$, iterating the Duhamel heat map in the ball of radius $2\|u(0)\|_{H^2} + 1$ has contraction ratio at most $K(1+R)\sqrt{l}/\nu$; choosing this below $1/4$ gives local existence, uniqueness by subdivision, the stated time regularity, and continuation as long as $\|u(t)\|_{H^2}$ remains finite. Smooth approximations converge in both heat norms by the same contraction. For propagation of higher integer smoothness $j \ge 2$, moving the weight gives $\|fg\|_{H^j} \lesssim_j \|f\|_{H^2}\|g\|_{H^j} + \|g\|_{H^2}\|f\|_{H^j}$; applying the heat estimate to $\divg(u\otimes u)$ on short subintervals with bounded $H^2$ norm justifies all smooth energy computations and limiting passages below.

\section{A positive commutator for enhanced dissipation and contour conjugation}\label{sec:commutator}

We develop the one-dimensional linear operator theory on the $y$-circle. Fix $k = \alpha p > 0$, $\ell = \beta r$, and $h = (k^2 + \ell^2)^{1/2}$. Negative values of $k$ follow by complex conjugation with reversal of $\ell$. On $\T_{2\pi}$ set
\[
  D = h^2 - \partial_y^2, \qquad
  A = 1 - D^{-1}, \qquad
  B_0 = S\partial_y + \frac{C}{2}.
\]
Throughout this section, definitions come in two versions. In the \emph{active} version we set
\[
  H = \sqrt{A}\,C\sqrt{A}, \qquad
  B = \sqrt{A}\,B_0\sqrt{A}, \qquad
  Y(f)^2 = \|Sf\|^2 + \|D^{-1/2}f\|^2.
\]
In the \emph{passive} version we replace $A$ by $1$ throughout and define $Y_0(f) = \|Sf\|$ (written $Y(f)$ when statements cover both versions simultaneously). Unsubscripted norms $\|\cdot\|$ denote $L^2(\T_{2\pi})$, and $|f|_j = \|D^{j/2}f\|$. Inner products $(\cdot,\cdot)$ are linear in the first slot. Define the formally self-adjoint operator $T = iB$. In this section $T$ denotes this operator; from Section~\ref{sec:early} onward, a standalone $T$ denotes a scalar time endpoint, while the operator $T$ appears only acting on functions, as in $Tf$.

The active commutator has a direct antecedent in Chen, Jia, Wei, and Zhang~\cite[\S5.1, (5.10)--(5.12)]{CJWZ25}. Identifying their two-dimensional modal parameter with $h$, setting $\Delta_{\mathrm{CJ}} = -D$ and $B_{\mathrm{CJ}} = CA$, and using $[X,Y] = XY - YX$, their operators $\Lambda_1 = [\Delta_{\mathrm{CJ}}, B_{\mathrm{CJ}}]$ and $\Lambda_2 = [\Lambda_1, B_{\mathrm{CJ}}]$ satisfy
\[
  \sqrt{A}\,\Lambda_1 A^{-1/2} = -2B, \qquad
  \sqrt{A}\,\Lambda_2 A^{-1/2} = 2[H,B],
\]
since $[\partial_y^2, C] = -2B_0$ and $\sqrt{A}\,B_{\mathrm{CJ}} A^{-1/2} = H$. Below we establish uniform full-circle coercivity across all frequencies $(k,\ell)$.

\begin{lemma}[Positive commutator]\label{lem:commutator}
Uniformly in the horizontal frequencies $(k,\ell)$ with $k \ge \alpha > 1$,
\begin{equation}\label{eq:comm-coercive}
  P = [H, B], \qquad
  c_0 Y(f)^2 \le (Pf, f) \le K Y(f)^2.
\end{equation}
\end{lemma}

\begin{proof}
In the passive case, direct computation gives $P = [C, S\partial_y + C/2] = S^2$. In the active case, write $d_n = h^2 + n^2$, $A_n = 1 - 1/d_n$, and $g = \sqrt{A}\,f$. In the Fourier basis $\{e^{iny}\}$, the off-diagonal entries of $H$ connecting $n$ to $n+1$ equal $\sqrt{A_n A_{n+1}}/2$; the upward entries of $B$ are these multiplied by $n + 1/2$, while the downward entries carry the opposite sign. Using $[H,B] = HB - BH$, direct matrix multiplication yields
\begin{equation}\label{eq:jacobi-form}
  (Pf, f) = \frac{1}{4}\sum_n A_{n+1}|g_{n+2} - g_n|^2
    + \sum_n \frac{2n^2}{d_{n+1}d_{n-1}}|g_n|^2.
\end{equation}
Indeed, the second off-diagonal entry in $g$ is $-A_{n+1}/4$, and grouping the difference squares off the diagonal leaves the diagonal remainder $n(A_{n+1} - A_{n-1})/2 = 2n^2/(d_{n+1}d_{n-1})$.

To recover $|g|_{-1}^2$, set $p_n = n/d_n$. Then
\[
  p_{n+1} - p_{n-1} = \frac{2(h^2 + 1 - n^2)}{d_{n+1}d_{n-1}}.
\]
For $|n| \le h/2$, this dominates a fixed positive multiple of $1/d_n$; for $|n| > h/2$, both its absolute value and $1/d_n$ are bounded by $K n^2/d_n^2$. Summing $(p_{n+1} - p_{n-1})|g_n|^2$ and shifting indices expresses the signed sum via $(|g_{n+2}|^2 - |g_n|^2)p_{n+1}$, which is bounded by $K |g|_{-1}\|Sg\|$ because $|p_{n\pm 1}| \lesssim d_n^{-1/2}$ and $\sum_n |g_{n+2} - g_n|^2 = 4\|Sg\|^2$. Absorbing half of $|g|_{-1}^2$ by Young's inequality gives $(Pf,f) \asymp \|Sg\|^2 + |g|_{-1}^2$. Finally, $A_n \ge 1 - \alpha^{-2} > 0$, and the symbols of $\sqrt{A} - 1$ and $A^{-1/2} - 1$ gain two derivatives in $|\cdot|_j$, so $\|S(f-g)\| \le K|g|_{-1}$. This proves~\eqref{eq:comm-coercive}.
\end{proof}

For the bounded functional calculus below, Soffer~\cite[Theorem~4.4]{Sof11} expresses a $\tanh$ commutator for dilation-analytic potentials through two imaginary conjugations sandwiched between $\sech$ factors; this provides the antecedent of~\eqref{eq:sech-tanh-id}. We construct the corresponding complex flow and multiplier calculus for our active and passive groups and establish uniformity in $(k,\ell)$.

\begin{lemma}[Complex change of variables]\label{lem:contour-map}
On analytic functions, define $F_a f = J_a^{1/2} f(Z_a)$, where
\[
  \partial_a Z_a = i\sin Z_a, \qquad Z_0 = y, \qquad J_a = \partial_y Z_a.
\]
For small complex $|a| \le a_0$, one has $Z_a - y = O(|a|\,|S|)$ and $J_a - 1 = O(|a|)$, with the latter estimate valid for any fixed number of derivatives. There exists a bounded invertible operator $V_a$ such that conjugation by $\exp(aT)$ on the active symmetrized variable $\sqrt{A}\,q$ is represented by $V_a F_a q$; in the passive case $V_a = I$. For $j \in \{-1, 0, 1\}$, $V_a$ and $V_a^{-1}$ are bounded on $|\cdot|_j$ uniformly in $(k,\ell)$ and $|a| \le a_0$, satisfy $V_a - V_0 = O(|a|)$ there, and $V_a - I$, $V_a^{-1} - I$ gain one derivative from $j = -1, 0$ (in particular $V_0 = \sqrt{A}$ in the active case). For the conjugated operator $H_a$, whenever $0 \le a \le a_0$ is real,
\begin{equation}\label{eq:Ha-coercive}
  \Rea(iH_a f, f) \ge c_1 a\,Y(f)^2, \qquad
  |((H_a - H)f, g)| \le K a\,Y(f)Y(g).
\end{equation}
Furthermore, the conjugated diffusion $D^a = V_a F_a D F_a^{-1} V_a^{-1}$ satisfies $\|D^a - D\|_{|\cdot|_1 \to |\cdot|_{-1}} = O(|a|)$.
\end{lemma}

\begin{proof}
The flow is given explicitly by $\tan(Z_a/2) = e^{ia}\tan(y/2)$ away from $y = \pi$, and by the reciprocal chart around $\pi$. Equivalently,
\[
  J_a = (\cos a - iC\sin a)^{-1}, \qquad \sin Z_a = J_a S,
\]
which establish all pointwise bounds, fix the continuous branch of $J_a^{1/2}$ with $J_0^{1/2} = 1$, and yield $F_a' = iB_0 F_a$. Conjugating $\partial_y$ gives $L_a = J_a^{-1/2}\partial_y J_a^{-1/2}$, so $D_a = h^2 - L_a^2$ differs from $D$ by $O(|a|)$ from order $j+2$ to $j$ for each integer $-2 \le j \le 2$ by the product rule and duality. Multiplication by a fixed smooth function is bounded on each $|\cdot|_j$. Since only finitely many orders enter this proof, the disk $|a| \le a_0$ may be shrunk simultaneously. The Neumann series yields $D_a^{-1}$ holomorphically with a two-derivative gain, and its same-order norm is at most $(1 + K|a|)h^{-2} < 1$ on a smaller disk since $h \ge \alpha > 1$. The binomial series therefore define $(1 - D_a^{-1})^{\pm 1/2}$ holomorphically, differing from $I$ by operators gaining two derivatives. For purely imaginary $a$, $F_a$ is a unitary real change of variable and these formulas coincide with genuine operator conjugation.

In the active case put $K_0 = i(B - B_0)$. The conjugates $F_a K_0 F_a^{-1}$, defined by substituting $D_a$ and $L_a$, gain one derivative, and their commutators with $C$ gain two. Indeed, $[D_a^{-1}, C] = -D_a^{-1}[D_a, C]D_a^{-1}$ gains three derivatives since $[D_a, C]$ has order $1$, the binomial series inherits the same commutator gain via telescoping sums on powers, and $[B_0, C]$ has order zero. Define $R_a$ by $R_0 = I$ and $R_a' = R_a(F_a K_0 F_a^{-1})$; Picard iteration converges with $j$-th term bounded by $(K|a|)^j/j!$, giving the stated gains for $R_a - I$ and $[R_a, C]$ by factoring one improving operator or commuting through the product. The inverse solves the reversed equation with minus sign. For $a = it$, the product $U(t) = R_{it} F_{it}$ satisfies $U' = U iT$ on smooth functions. To verify the generator on the left, construct $G' = iT G$, $G(0) = I$ by iterating
\[
  G(t) = F_{it} + \int_0^t F_{i(t-s)} iK_0 G(s)\,ds.
\]
At each fixed integer order, the real flow $F_{it}$ is bounded on compact time intervals by differentiating its smooth coordinate map (and by duality for negative orders), while the Fourier coefficients of $K_0$ couple only nearest neighbors with amplitude $O(d_n^{-1/2})$, gaining one derivative at every order. The iteration therefore converges with a factorial denominator on every compact interval. Skew-symmetry of $iT$ gives uniqueness by differentiating $\|u\|^2$, hence the group law by time translation and unitarity by inversion. Differentiating $U(t)G(-t)$ yields zero, so $U(t) = G(t)$ has generator $iT$ on both sides. In particular, $V_a' + V_a iB_0 = T V_a$ holds first for imaginary $a$ and hence throughout $|a| \le a_0$ as an identity from order $1$ to order $0$ by holomorphic continuation. Setting
\[
  V_a = R_a(1 - D_a^{-1})^{1/2}, \qquad
  H_a = R_a(1 - D_a^{-1})^{1/2} C(Z_a)(1 - D_a^{-1})^{1/2} R_a^{-1}
\]
(and $H_a = C(Z_a)$ in the passive case) proves all operator bounds and the diffusion estimate, since $V_0$ commutes with $D$.

Finally, $C(Z_a) - C = O(|a|S^2)$ by the flow equations. Conjugating this multiplication by $R_a$ preserves a $Y$-form bound because $R_a - I$ and its adjoint map order $-1$ to order $0$. Every term in $H_a - C$ other than that conjugated multiplication gains two derivatives from order $-1$ to order $1$: writing $P_a = (1 - D_a^{-1})^{1/2}$ and $C_a = C(Z_a)$, we split $P_a C_a P_a - C_a = (P_a - I)C_a P_a + C_a(P_a - I)$ inside the conjugation and $R_a C R_a^{-1} - C = [R_a, C]R_a^{-1}$ outside. Thus $H_a - H$ is holomorphic with a uniform $Y$-form bound on a disk. Its first-order coefficient is $[T, H] = -iP$ (checked along imaginary $a$ on smooth functions), and the remainder is $O(|a|^2)Y(f)Y(g)$ by Cauchy's integral formula on a slightly smaller circle. Equations~\eqref{eq:comm-coercive} and~\eqref{eq:Ha-coercive} follow.
\end{proof}

\begin{lemma}[Bounded hyperbolic multipliers]\label{lem:multipliers}
Set $R(b) = \sech(bT)$ and $M(b) = \tanh(bT)$ (distinct from $R_a$ in Lemma~\ref{lem:contour-map}). For $0 < b \le b_0$ sufficiently small, both operators are self-adjoint contractions on $L^2$, uniformly bounded on orders $1$ and $-1$ and in $Y$. They satisfy
\begin{equation}\label{eq:sech-tanh-id}
  R'(b) = -T M(b) R(b), \qquad
  \Rea(iHf, M(b)f) = \frac{1}{2}\Rea\bigl(iH_b R(b)f, R(b)f\bigr).
\end{equation}
Denoting the passive multiplier by $M_0(b)$, the difference $M(b) - M_0(b)$ maps order $-1$ to order $0$ uniformly. Moreover, for any bounded scalar function $s = s(y,z)$ with bounded $\partial_y s$, at fixed $k$ we have the weighted commutator bound
\begin{equation}\label{eq:M0-comm}
  \|[M_0(b), s]g\| \lesssim b\,\|\partial_y s\|_\infty \|Sg\|.
\end{equation}
\end{lemma}

\begin{proof}
Let $G(t) = \exp(itT)$ be the unitary group of Lemma~\ref{lem:contour-map}. Iteration gives $\|G(t)\|_{|\cdot|_{\pm 1} \to |\cdot|_{\pm 1}} \le K e^{K|t|}$. Differentiating $G(t)G_0(-t)$ and integrating shows that $G(t) - G_0(t)$ maps order $-1$ to order $0$ with norm at most $K|t|e^{K|t|}$. Likewise, $[\partial_y, G(t)]$ maps order $1$ to order $0$ with norm at most $K|t|e^{K|t|}$ since $[\partial_y, B]$ has order $1$.

The passive group $G_0(t) = F_{it}$ acts fiberwise in $z$ by the real flow $\Phi_t = Z_{it}$ with its unitary half-density. Its speed is $|S(\Phi_t)|$ since $\dot\Phi_t = -S(\Phi_t)$, and $dS(\Phi_t)/dt = -C(\Phi_t)S(\Phi_t)$. Consequently, for every $u$ between $0$ and $t$, $|S(\Phi_u)| \le e^{|t-u|}|S(\Phi_t)|$ (including at the fixed points $S = 0$). Integrating $\partial_y s$ along the trajectory from either endpoint gives
\[
  |s(\Phi_t(y), z) - s(y, z)|
  \le |t|e^{|t|}\|\partial_y s\|_\infty \min\bigl\{|S(y)|, |S(\Phi_t(y))|\bigr\}.
\]
Since $[G_0(t), s]g = (s\circ\Phi_t - s)G_0(t)g$, retaining the transported endpoint weight $|S(\Phi_t)|$ and using unitarity of $G_0(t)$ yields $\|[G_0(t), s]g\| \le |t|e^{|t|}\|\partial_y s\|_\infty \|Sg\|$. This holds in particular for $s = S$ and allows arbitrary mixing of the $z$-modes.

Introduce the kernels
\[
  r_b(t) = (2b)^{-1}\sech\Bigl(\frac{\pi t}{2b}\Bigr), \qquad
  m_b(t) = (2ib)^{-1}\csch\Bigl(\frac{\pi t}{2b}\Bigr),
\]
and define $R(b) = \int_{\R} r_b(t)G(t)\,dt$ and $M(b) = \pv\int_{\R} m_b(t)G(t)\,dt$, subtracting $G(0)$ near $t = 0$ on smooth functions. In the passive commutator $[M_0(b), s]$, the factor $|t|$ cancels the singularity at $t = 0$, leaving an absolutely convergent integral:
\[
  \int_{\R} |m_b(t)|\,|t|e^{|t|}\,dt
  = \frac{b}{2}\int_{\R}\frac{|u|\,e^{b|u|}}{|\sinh(\pi u/2)|}\,du
  \lesssim b
\]
for $b \le b_0 < 1$, which proves~\eqref{eq:M0-comm}.

With the Fourier transform convention $\widehat K(\lambda) = \int_{\R} K(t)e^{it\lambda}\,dt$, the transforms of $r_b$ and $m_b$ are $\sech(b\lambda)$ and $\tanh(b\lambda)$. Indeed, integrating $r_b(t)e^{it\lambda}$ around the rectangle of height $2ib$ and sending the vertical sides to infinity gives $(1 + e^{-2b\lambda})\widehat r_b(\lambda) = 2e^{-b\lambda}$ from the simple pole at $t = ib$ (verified by integrating the Cauchy--Riemann equations over the rectangle minus a small disk around $ib$). For $0 < a < b$, the shifted kernels $r_b(t \pm ia)$ have transforms $e^{\pm a\lambda}\widehat r_b(\lambda)$ by the same contour with no enclosed pole. As $a \uparrow b$, their limits are $\delta_0 \pm m_b$ because their principal parts are $\pm(\pi i(t \mp i(b-a)))^{-1}$, whose even parts integrate to $1$ in the limit via the arctangent while the odd parts converge after subtracting the value at zero.

This scalar calculus transfers directly to $G(t)$: products of operator integrals correspond to kernel convolution by the group law. For principal values, subtracting the value at zero in each odd integral makes the mixed difference on smooth vectors $O(|ts|)$ near the origin by two differentiations, so the convolution identities hold as distributional identities tested against smooth matrix elements with exponential tail decay. Uniqueness of scalar kernels from their transforms follows by Fourier inversion on smooth compactly supported test functions. In particular, $M(b)^2 + R(b)^2 = I$, $R'(b) = -TM(b)R(b)$, and both operators are symmetric by kernel reflection; hence $\|M(b)f\|^2 + \|R(b)f\|^2 = \|f\|^2$, proving the contraction assertions by density. Integrating the commutator and difference bounds for $G(t)$ against $r_b$ and $m_b$ (where $|t|$ removes the singularity) gives the difference bound $M(b) - M_0(b)$, the order-$1$ bound, and the $Y$ bound (commuting $S$ through the passive operator and adding the difference bound); order $-1$ follows by duality.

Finally, for $|\Rea z| < b$, define the bounded operator $E_z = \int_{\R} r_b(t + iz)G(t)\,dt$. For purely imaginary $z$, $E_z$ equals the translated group times $R(b)$, so $R(b) H_z R(b) = E_z H E_{-z}$ for small complex $z$ by holomorphic continuation from the imaginary axis. Passing to the boundary $z = b$ in smooth matrix elements via the shifted-kernel limits above yields $R(b) H_b R(b) = (I + M(b))H(I - M(b))$. Multiplying by $i$ and taking real parts gives the second identity in~\eqref{eq:sech-tanh-id}.
\end{proof}

Fix $\sigma = 1/1000$. For both the active and passive versions, define
\[
  M_* = M(b_0) + \int_0^{b_0} b^{\sigma - 1} M(b)\,db, \qquad
  L(f)^2 = Y(R(b_0)f)^2 + \int_0^{b_0} b^\sigma Y(R(b)f)^2\,db,
\]
using a subscript $0$ for the passive version ($M_{*,0}$ and $L_0$). Choose $b_0 < 1$ inside the disk of Lemma~\ref{lem:contour-map} so that $\pi/(2b_0)$ exceeds twice the growth exponents in the group estimates of Lemma~\ref{lem:multipliers}, and take $\nu_0^2 < b_0$. All constants below may depend on these fixed choices. Integrating~\eqref{eq:M0-comm} with total factor $b_0 + b_0^{1+\sigma}/(1+\sigma)$ yields
\begin{equation}\label{eq:Mstar0-comm}
  \|[M_{*,0}, s]g\| \lesssim \|\partial_y s\|_\infty \|Sg\|.
\end{equation}

\begin{lemma}[Energy coercivity and active-to-passive coupling]\label{lem:energy-coupling}
Define $\cE(f) = (f, (I + \kappa M_*)f)$. For $\kappa > 0$ sufficiently small, $\cE(f)$ is equivalent to $\|f\|^2$, and for $0 \le a \le a_0$ sufficiently small,
\begin{equation}\label{eq:coercivity}
  \Rea\bigl((\nu D^a + ik H_a)f,\, (I + \kappa M_*)f\bigr)
  \gtrsim \nu|f|_1^2 + k L(f)^2 + ak Y(f)^2 + \sqrt{\nu k}\,\|f\|^2.
\end{equation}
At $a = 0$, the active-to-passive coupling satisfies
\begin{equation}\label{eq:coupling-loss}
  |\ell(S D^{-1} A^{-1/2} f, g)|
  \lesssim \nu^{-2\sigma} L(f) L_0(g) + \nu^2 \|f\|\|g\|.
\end{equation}
\end{lemma}

\begin{proof}
The first three terms on the right of~\eqref{eq:coercivity} follow directly from Lemmas~\ref{lem:contour-map} and~\ref{lem:multipliers} by taking $\kappa$ small enough to absorb the diffusion and $H_a - H$ perturbation errors, and $a_0$ small enough for the diffusion. For the enhanced-dissipation term $\sqrt{\nu k}\,\|f\|^2$, note first that in either version $\|v\|^2 \lesssim \|Sv\|\,|v|_1$ by integrating $(SC)' = 1 - 2S^2$ against $|v|^2$. Moreover,
\[
  |(Tv, u)| \lesssim Y(v)|u|_1 + \|v\|\|u\|,
\]
by integrating the $S\partial_y$ term by parts and bounding the zero-order pairing by Cauchy--Schwarz (in the active case $B - B_0$ gains one derivative, contributing $|v|_{-1}|u|_1$). For $u = M(b)v$ the extra term $\|v\|\|u\|$ is bounded by $K\|Sv\|\,|v|_1$. Differentiating $\|R(b)f\|^2$ via~\eqref{eq:sech-tanh-id} with $v = R(b)f$, noting $\lim_{b\downarrow 0}\|R(b)f\|^2 = \|f\|^2$ by the approximate identity $r_b$, and integrating over $[0, b_0]$ using $\int_0^{b_0} b^{-\sigma}\,db < \infty$ yields $\|f\|^2 \lesssim L(f)|f|_1$; Young's inequality then produces $\sqrt{\nu k}\,\|f\|^2$.

For~\eqref{eq:coupling-loss}, write $W = D^{-1} A^{-1/2}$. We claim
\[
  h\bigl(\|Wv\| + \|WTv\| + \|S\partial_y Wv\|\bigr) \lesssim Y(v).
\]
The first term is immediate; for the second write $B_0 v = \partial_y(Sv) - Cv/2$ and use the one-derivative gain of $B - B_0$; for the third commute $S$ past $\partial_y W$, observing that the Fourier symbol $n d_n^{-1}(1 - 1/d_n)^{-1/2}$ varies by $O(d_n^{-1})$ in a unit step by differentiation. Now differentiate $\ell(SW R(b)f, R_0(b)g)$ using~\eqref{eq:sech-tanh-id}. In the first term apply $W T M(b) R(b)$; in the second move $T_0$ onto $S W R(b)f$, producing an outer $S$ times $O(1)Wv$ or $S\partial_y Wv$. The $Y$-bounds of Lemma~\ref{lem:multipliers} therefore bound the derivative by $K Y(R(b)f)Y_0(R_0(b)g)$, and the same estimate holds at $b = b_0$. Integrating from $b_0$ down to $0$, Cauchy--Schwarz on $[\nu^2, b_0]$ costs $\nu^{-2\sigma}$ while $[0, \nu^2]$ is controlled by the unweighted norms, giving~\eqref{eq:coupling-loss}. In applications $g$ may be replaced by $(I + \kappa M_{*,0})g$, which commutes with $R_0$ and preserves $Y_0$.
\end{proof}

\begin{lemma}[Velocity-level coupling without viscosity loss]\label{lem:coupling-noloss}
With $W = D^{-1} A^{-1/2}$,
\begin{equation}\label{eq:coupling-vel}
  \bigl|(\ell/h)(SW f, g)\bigr| \lesssim L(f) L_0(g).
\end{equation}
\end{lemma}

\begin{proof}
Integrating $M'(b) = T R(b)^2$ (verified by the scalar kernel calculus of Lemma~\ref{lem:multipliers}, with strong limits $R(0) = I$, $M(0) = 0$) puts the derivative of $R(b)$ into the form
\[
  R'(b) = -b T^2 \int_0^1 R(\theta b)^2 R(b)\,d\theta.
\]
We claim
\[
  \|W T^2 v\| + \|S^{-1} T_0^2(SWv)\| \lesssim Y(v),
\]
where the quotient by $S$ cancels algebraically before taking norms. Indeed, $T^2 - T_0^2$ is bounded on order $-1$ because $T - T_0$ gains one derivative from orders $-1$ and $-2$. By the product rule,
\[
  T_0^2 v = -\partial_y^2(S^2 v) + \partial_y(p v) + r v,
  \qquad p = 2SC, \quad r = \frac{1}{2}S^2 - \frac{1}{4}C^2;
\]
after applying $W$, the first term costs $K\|Sv\|$ and the remaining terms cost $K|v|_{-1}$. For the second norm, $B_0(Su) = S(S\partial_y + 3C/2)u$; applying this twice leaves an upper bound $K(\|Wv\| + \|S\partial_y Wv\| + \|S^2\partial_y^2 Wv\|)$. The first two terms were controlled in Lemma~\ref{lem:energy-coupling}. For the third, commuting $S^2$ past $\partial_y^2 W$ involves a bounded symbol whose step-two difference is $O(d_n^{-1/2})$ by differentiation, so the commutator costs $K|v|_{-1}$.

Differentiating $(\ell/h)(SW R(b)f, R_0(b)g)$, moving $T_0^2$ onto the first slot in the second term, and placing the outer $S$ on the smoothed second argument, Lemma~\ref{lem:multipliers} bounds the averages of $R(\theta b)^2$ in $Y$ and $R_0(\theta b)^2$ in $Y_0$. Hence the derivative is at most $K b\, Y(R(b)f)Y_0(R_0(b)g)$, which integrates over $[0, b_0]$ without viscosity loss since $b \le b^\sigma$. The endpoint at $b_0$ is already controlled by Lemma~\ref{lem:energy-coupling}.
\end{proof}

\section{The initial interval and global control of the streamwise mean}\label{sec:early}

In terms of $v = w_2$, $q = \Delta v$, $\eta = \partial_z w_1 - \partial_x w_3$, and $\nabla_h = (\partial_x, \partial_z)$, solving the horizontal divergence and curl equations at fixed horizontal frequencies $(k,\ell)$ with $k \ne 0$ gives the reconstruction formulas
\begin{equation}\label{eq:reconstruct}
  v = -D^{-1} q, \qquad
  w_1 = h^{-2}(-i\ell\eta + ik\partial_y v), \qquad
  w_3 = h^{-2}(ik\eta + i\ell\partial_y v).
\end{equation}
Writing $N = u\cdot\nabla u$ and $P_N = \sum_{i,j} \partial_i u_j \partial_j u_i$, taking the divergence of~\eqref{eq:ns} yields $\Delta p = 2S\partial_x v - P_N$ since $\partial_x\bar u_2 = 0$. Applying $\Delta$ to the second component of~\eqref{eq:ns}, the term $2C'\partial_x\partial_y v$ cancels the corresponding pressure term; taking the vertical curl $\partial_z(\cdot)_1 - \partial_x(\cdot)_3$ gives the second equation below, with right-hand sides projected to nonzero $x$-modes:
\begin{equation}\label{eq:q-eta-sys}
  \begin{split}
    q_t + \nu D q + ik C A q &= -\Delta N_2 + \partial_y P_N, \\
    \eta_t + \nu D\eta + ik C\eta &= i\ell S v - \partial_z N_1 + \partial_x N_3.
  \end{split}
\end{equation}
Here and below, writing $(k,\ell)$ on a nonlinear product denotes its output Fourier coefficient.

Introduce the pointwise-in-time norms
\[
  X = \|q\| + \|\partial_x\eta\|, \quad
  Y_1 = \|\nabla q\| + \|\nabla\partial_x\eta\|, \quad
  Z = \|w\|_{H^2}, \quad
  M = \|m\|_{H^2}, \quad
  B_s = \|s\|_{H^2}.
\]
Directly from~\eqref{eq:reconstruct},
\begin{equation}\label{eq:X-Y1-control}
  \|v\|_{H^2} + \|\nabla_h w\| + \|\partial_x\nabla_h w\| + \|\partial_z\nabla_h w_3\| \lesssim X,
  \qquad
  \|w\|_{H^1} + \|\nabla_h w\|_{H^1} \lesssim Y_1.
\end{equation}
Indeed, multiplying the $\eta$-component by $h$ costs one $\eta$, while for $w_3$ multiplying by $h^2$ costs $k\eta$; two horizontal derivatives on the $v$-component are bounded by $h|\partial_y v|$, and one additional derivative yields the second bound. We also have
\[
  \|w\|_\infty \lesssim X^{1/2} Z^{1/2}.
\]
To verify this, apply Cauchy--Schwarz in Fourier space with squared weight $|k|h(h^2 + n^2)$: summing its reciprocal over $n$ yields $O(1/(|k|h^2))$, and summing over $\ell$ yields $O(1/k^2)$, which is summable in $k$.

\begin{lemma}[Early wave inequalities]\label{lem:early-waves}
On $[0, T]$, set $W(t) = e^{d_0\sqrt{\nu}\,t}$ with a fixed sufficiently small $d_0 > 0$, and define
\[
  \cX = \|WX\|_\infty + \nu^{1/4}\|WX\|_{L^2_t} + \sqrt{\nu}\|W Y_1\|_{L^2_t}, \qquad
  \cZ = \|WZ\|_\infty + \sqrt{\nu}\|Ww\|_{L^2_t H^3},
\]
where time norms without a spatial index act on scalar functions of $t$. Then
\begin{equation}\label{eq:early-X}
  \cX \lesssim \nu^{-2\sigma}\Bigl[\varepsilon + \nu^{-1/2}
    \bigl\|W\bigl\{B_s X + M(Y_1 + Z) + XZ + X Y_1\bigr\}\bigr\|_{L^2_t}\Bigr],
\end{equation}
\begin{equation}\label{eq:early-Z}
  \cZ \lesssim \varepsilon + \nu^{-3/4}\cX
    + \nu^{-1/2}\|W(B_s + M + Z)Z\|_{L^2_t}.
\end{equation}
\end{lemma}

\begin{proof}
Test~\eqref{eq:q-eta-sys} for $f = \sqrt{A}\,q$ and $g = ik\eta$ against the energies of Lemma~\ref{lem:energy-coupling}. Multiplying by $W(t)$ subtracts $d_0\sqrt{\nu}$, which is absorbed by~\eqref{eq:coercivity}. A divergence flux costs $K\nu^{-1/2}$ times its $L^2$ norm by the order-$1$ multiplier bounds and Young's inequality. For the active-to-passive coupling into $g$, estimate~\eqref{eq:coupling-loss} carries the extra factor $k$: its first term is bounded by $K\nu^{-2\sigma}$ times the product of the two dissipation square roots, while in the second term $k\nu^2 \le \nu h^2$ is absorbed by diffusion. Let $I_f, I_g$ be the square roots of the supremum in time of the weighted squared norm plus the time integral of~\eqref{eq:coercivity}, summed over horizontal modes (taking the supremum after summing), and let $J_F$ be the weighted spacetime $L^2$ norm of all fluxes. The integrated energy tests yield
\[
  I_f^2 \lesssim \varepsilon^2 + \nu^{-1} J_F^2, \qquad
  I_g^2 \lesssim \varepsilon^2 + \nu^{-1} J_F^2 + \nu^{-2\sigma} I_f I_g.
\]
Absorbing half of $I_g^2$ and applying~\eqref{eq:coercivity} gives~\eqref{eq:early-X} with flux norm $\|(\nabla N_2)_{\ne}\| + \|(P_N)_{\ne}\| + \|\partial_x N\|$, where $(\cdot)_{\ne}$ removes the $x$-average.

To bound this flux norm, discard products of two streamwise means (which vanish under $(\cdot)_{\ne}$ and $\partial_x$). For two waves: $\nabla(w\cdot\nabla v)$ costs $K Z X$ by $H^2 \cdot H^1 \to H^1$ and~\eqref{eq:X-Y1-control}; pressure terms containing $v$ cost the same by $H^1 \cdot H^1 \to L^2$; in the horizontal pressure sum $\partial_i w_j \partial_j w_i$, apply~\eqref{eq:aniso-prod} with derivative $j$ on $w_i$, using~\eqref{eq:X-Y1-control} to control $\partial_j\partial_i w_j$ for both horizontal $j$; in $\partial_x w_j \partial_j w$ the same argument handles horizontal $j$, while $j=2$ uses $\|\partial_x v\|_{H^1} \lesssim X$; finally $w_j\partial_j\partial_x w$ costs $Z X$ for horizontal $j$ and $X Y_1$ for $j = 2$. For one roll and one wave, terms with a differentiated roll or with the roll in the second slot cost $K M Z$ by $H^2, H^1$ product rules, while an undifferentiated roll multiplying $\nabla\partial_x w$ costs $K M Y_1$. For one streak, the nonzero contributions are $\nabla(s\partial_x v)$, $s\partial_x^2 w$, and $(\partial_j s)\partial_x w_j$ ($j=2,3$); each costs $K B_s X$, using~\eqref{eq:aniso-prod} and~\eqref{eq:X-Y1-control} for the last. This proves~\eqref{eq:early-X}.

For~\eqref{eq:early-Z}, apply $\Delta$ to the projected wave equation and test against $\Delta w$. The principal linear transport is skew-symmetric, while its commutator and the lift term cost $K(Y_1 + X)$ in $L^2$ by~\eqref{eq:X-Y1-control}. Nonlinear transport in $H^1$ costs $K(B_s + M + Z)Z$ by the product rules and pairs with a third derivative. The exponential weight contributes $K\sqrt{\nu}\int W^2 Z^2$; using $Z^2 \lesssim \|w\|_{H^1}\|w\|_{H^3} \lesssim Y_1\|w\|_{H^3}$ absorbs half the available diffusion and leaves $K\int W^2 Y_1^2 \lesssim \nu^{-1}\cX^2$. The same interpolation gives
\[
  \|W Z\|_{L^2_t} \lesssim \nu^{-1/2}(\cX \cZ)^{1/2}.
\]
Thus the linear commutator pairs at cost at most $K\nu^{-1}\cX^{3/2}\cZ^{1/2}$, bounded by a small multiple of $\cZ^2$ plus $K\nu^{-4/3}\cX^2$ by Young's inequality. Both $\nu^{-1}\cX^2$ and $\nu^{-4/3}\cX^2$ are dominated by $\nu^{-3/2}\cX^2$; taking the supremum and square root proves~\eqref{eq:early-Z}.
\end{proof}

\begin{lemma}[Mean forcing]\label{lem:mean-forcing}
Let $F = -\overline{w\cdot\nabla w}$. If $\cX \le A_*$ and $\cZ \le A_*\nu^{-3/4}$ on $[0, T]$, then
\begin{equation}\label{eq:mean-forcing}
  \|W F\|_{L^2_t H^1} \lesssim A_*^2 \nu^{-19/20}.
\end{equation}
\end{lemma}

\begin{proof}
The interpolation established in the proof of Lemma~\ref{lem:early-waves} gives $\|W Z\|_{L^2_t} \lesssim A_*\nu^{-7/8}$. In $F = -\overline{w\cdot\nabla w}$, the vertical-advection term $v\partial_y w$ costs $X Z$ in $H^1$, integrating to $A_*^2\nu^{-7/8}$. For the horizontal terms, when both derivatives fall on the second factor (or no extra derivative is applied), the cost is $K X^{1/2} Z^{1/2} Y_1$, integrating via the supremum of $X^{1/2}Z^{1/2}$ and $L^2_t$ of $Y_1$ to $A_*^2 \nu^{-3/8 - 1/2} = A_*^2 \nu^{-7/8}$. When one derivative lands on each factor, the two-dimensional averaged product estimate of Section~\ref{subsec:conventions} with exponents $(1, 1/10)$ bounds the $L^2$ norm by $K Z X^{9/10} Z^{1/10}$, whose $L^2_t$ norm costs $A_*^2 \nu^{-7/8 - 3/40} = A_*^2 \nu^{-19/20}$.
\end{proof}

Writing $\nabla' = (\partial_y, \partial_z)$ and letting $\Proj'$ be the two-dimensional solenoidal projection on $\T_{2\pi}\times\T_{2\pi/\beta}$, the streamwise-averaged equations take the exact form
\begin{equation}\label{eq:mean-sys}
  \begin{split}
    m_t - \nu\Delta' m &= -\Proj'(m\cdot\nabla' m) + \Proj' F_{2,3}, \\
    s_t - \nu\Delta' s &= S m_2 - m\cdot\nabla' s + F_1.
  \end{split}
\end{equation}
Every right-hand side has zero spatial integral by solenoidality and periodicity; in particular $\int S m_2 = 0$ because the $z$-average of $m_2$ is independent of $y$. Hence the spatially constant components $\langle m\rangle$ and $\langle s\rangle$ are invariant in time.

\begin{lemma}[Global mean bounds]\label{lem:mean-bounds}
Suppose $\|F\|_{L^2(0,T;H^1)} \le \varepsilon\sqrt{\nu}$ and $\varepsilon \le c\,\nu^{3/2}$ with $c > 0$ sufficiently small. Then on $[0, T]$,
\begin{equation}\label{eq:mean-global}
  M(t) \lesssim \varepsilon, \qquad
  B_s(t) \lesssim \varepsilon\bigl(1 + \min(t, \nu^{-1})\bigr).
\end{equation}
Moreover, if $F \in L^2([0,\infty); H^1)$ and the total perturbation momentum vanishes, then $M(t) + B_s(t) \to 0$ as $t \to \infty$.
\end{lemma}

\begin{proof}
Testing the nonconstant roll equation in $H^2$ gives, as long as $M \le c_M \nu$,
\[
  \frac{d}{dt}\|m - \langle m\rangle\|_{H^2}^2 + c_2 \nu\|m - \langle m\rangle\|_{H^3}^2
  \lesssim \nu^{-1}\|F\|_{H^1}^2,
\]
since the roll transport costs $K M\|m - \langle m\rangle\|_{H^2}$ in $H^1$ and is absorbed by the spectral gap of $-\Delta'$ on zero-mean functions. Integrating improves the bootstrap assumption $M \le c_M\nu$ by continuity for small $c$. The same $H^2$ energy test for the nonconstant streak yields an additional linear lift-up term $K\varepsilon\|s - \langle s\rangle\|_{H^2}$ on the right-hand side, estimating $S m_2$ directly in $H^2$. For $t \le \nu^{-1}$, the running maximum $B = \sup_{0\le r\le t}\|s(r) - \langle s\rangle\|_{H^2}$ therefore satisfies $B^2 \le K\varepsilon^2 + K\varepsilon t B$, whence $B \lesssim \varepsilon(1 + t)$ by the quadratic inequality. For all $t \ge 0$, absorbing the lift-up term into half the spectral gap leaves $K\varepsilon^2/\nu$, and integrating with the decaying exponential of the remaining gap proves~\eqref{eq:mean-global}. Finally, if $F \in L^2([0,\infty); H^1)$ and $\langle m\rangle = \langle s\rangle = 0$, the squared roll norm tends to zero by the spectral gap (splitting the convolution of an $L^1$ function with a decaying exponential at $t/2$), and the streak follows identically with the additional forcing $K M(t)^2/\nu \to 0$.
\end{proof}

\begin{proposition}[Initial interval]\label{prop:initial}
Up to $T_* = \nu^{-7/10}$, the solution exists and satisfies
\begin{equation}\label{eq:initial-bounds}
  \cX + \nu^{3/4}\cZ \le \varepsilon\nu^{-1/300}, \qquad
  \|F\|_{L^2(0,T_*;H^1)} \le \frac{\varepsilon\sqrt{\nu}}{4},
\end{equation}
together with the lower-norm control
\begin{equation}\label{eq:initial-low}
  \sup_{t\in[0,T_*]} W(t)\bigl(\|v(t)\|_{H^2} + \|w(t)\|_2\bigr) \lesssim \varepsilon.
\end{equation}
\end{proposition}

\begin{proof}
The case $\varepsilon = 0$ follows by uniqueness. For $\varepsilon > 0$, suppose on a shorter subinterval that $\cX + \nu^{3/4}\cZ \le A_* := 2\varepsilon\nu^{-1/300}$. By Lemma~\ref{lem:mean-forcing}, the ratio $\|F\|_{L^2_t H^1}/(\varepsilon\sqrt{\nu})$ is at most $K c\,\nu^{1/20 - 2/300}$, which is less than $1/4$ for small $\nu_0$, so Lemma~\ref{lem:mean-bounds} applies with $M \lesssim \varepsilon$ and $B_s \lesssim \varepsilon\nu^{-7/10}$. In~\eqref{eq:early-X}, the four nonlinear groups inside the $L^2_t$ norm are bounded respectively by
\[
  K\varepsilon A_* \nu^{-19/20}, \qquad
  K\varepsilon A_* \nu^{-7/8}, \qquad
  K A_*^2 \nu^{-7/8}, \qquad
  K A_*^2 \nu^{-1/2},
\]
where $X Z$ puts $X$ in $L^\infty_t$ and $W Z$ in $L^2_t$. Since $1/300 > 2\sigma = 1/500$ and $1/20 > 2\sigma + 1/300$, we obtain $\cX/A_* \to 0$ uniformly as $\nu_0 \downarrow 0$. In~\eqref{eq:early-Z}, the nonlinear term is at most $K A_*^2 \nu^{-1/2 - 3/4 - 7/8}$, whose ratio to $A_*\nu^{-3/4}$ is $O(c\,\nu^{1/8 - 1/300})$. Hence the combined bound strictly improves (including at $t = 0$ for small $\nu_0$), and continuity together with the local continuation theory of Section~\ref{subsec:conventions} yields~\eqref{eq:initial-bounds} on $[0, T_*]$.

To obtain~\eqref{eq:initial-low} without derivative loss, repeat the energy integration of Lemma~\ref{lem:early-waves} with $g = ik\eta/h$ and the loss-free coupling~\eqref{eq:coupling-vel} in place of~\eqref{eq:coupling-loss}. The right-hand flux norm only decreases because $1/h \le 1$ commutes with the linear operator and derivatives, and no factor $\nu^{-2\sigma}$ appears in front of the bracket in~\eqref{eq:early-X}. The four nonlinear bounds above, multiplied by $\nu^{-1/2}$, are $O(\varepsilon)$ since $1/20 > 2/300$. Therefore
\[
  \sup_{t\in[0,T_*]} W(t)\bigl(\|q(t)\| + \|\partial_x(-\Delta_h)^{-1/2}\eta(t)\|\bigr) \lesssim \varepsilon,
  \qquad \Delta_h = \partial_x^2 + \partial_z^2.
\]
By~\eqref{eq:reconstruct} and $\|\eta/h\| \le \|k\eta/h\|/\alpha$, this proves~\eqref{eq:initial-low}. Moreover, on $[T_*/2, T_*]$, the weight $W(t) = e^{d_0\sqrt{\nu}\,t}$ makes both $\|w(t)\|_{H^2}$ and the tail of $\|F\|_{L^2_t H^1}$ exponentially small.
\end{proof}

\section{Comparison mean flows and the linearized contour system}\label{sec:comparison}

Fix any $T \ge T_*$ and define the dimensionless timescale parameter
\[
  \tau = \min(\nu T, 1), \qquad \nu^{3/10} \le \tau \le 1.
\]
Suppose~\eqref{eq:mean-global} holds up to $T/2$. Start the mean system~\eqref{eq:mean-sys} at time $T/2$ from the actual mean $(\bar u_1, \bar u_2, \bar u_3)(T/2)$ with \emph{zero} wave forcing ($F \equiv 0$) for $t \ge T/2$; in Sections~\ref{sec:comparison}--\ref{sec:moving} only, we denote this separately evolved comparison mean by $(s, m)$. The linear problem analyzed in Sections~\ref{sec:comparison}--\ref{sec:moving} is the nonzero-mode linearization of~\eqref{eq:ns} around $(C + s, m)$. It preserves each streamwise frequency $k$, while mixing spanwise modes $\ell$.

\begin{lemma}[Analytic estimates for the comparison mean]\label{lem:analytic-mean}
On $[T, 2T]$, the comparison mean $(s, m)$ satisfies Fourier $H^2$ bounds with exponential weight $\exp(c_3\sqrt{\tau}\,|\xi'|)$, $\xi' = (n, \ell)$, of size at most $K\varepsilon$ for $m$ and $K\varepsilon\tau/\nu$ for $s$. Consequently, spending at most half this analyticity radius, their absolute Fourier sums including all derivatives up to order $j$ ($0 \le j \le 3$) are bounded by
\begin{equation}\label{eq:ms-bounds}
  \fm_j = K\varepsilon\,\tau^{-\lambda_j}, \qquad
  \fs_j = K\varepsilon\,\frac{\tau^{1-\lambda_j}}{\nu}, \qquad
  \lambda_0 = 0, \qquad
  \lambda_j = \frac{j - 1 + 1/10}{2}\quad (1 \le j \le 3).
\end{equation}
Here and below, derivative bounds of order $j$ control all derivatives of orders $\le j$, and $K$ may be enlarged finitely many times.
\end{lemma}

\begin{proof}
Repeating the proof of Lemma~\ref{lem:mean-bounds} with initial time $T/2$ and $F \equiv 0$ yields the unweighted $H^2$ bounds up to $2T$, noting that $1 + T \lesssim \tau/\nu$ when $\tau < 1$ and using the spectral gap when $\tau = 1$. For any target time in $[T, 2T]$, start at distance $\tau/(4\nu)$ before it (still inside $[T/2, 2T]$) and increase the Gevrey/analytic radius linearly from $0$ to $c_3\sqrt{\tau}$. In the squared weighted energy, differentiating the weight costs at most half of a reserved fraction of the diffusion plus $K\nu/\tau$ times the weighted energy via $2ab \le a^2 + b^2$. The product estimates of Section~\ref{subsec:conventions} hold with the exponential weight, and multiplication by $S$ is bounded by a fixed constant because the radius is uniformly bounded. Assuming the weighted roll norm stays below a fixed large multiple of $\varepsilon$, the nonlinear terms absorb as in Lemma~\ref{lem:mean-bounds}, while the integrating factor for $K\nu/\tau$ over length $\tau/(4\nu)$ is at most $\exp(K/4)$. Choosing the multiple first and then $c$ small closes the roll bound. The streak accumulates at most the interval length times $K\varepsilon$ in norm, as in the running-maximum argument of Lemma~\ref{lem:mean-bounds} with the bounded integrating factor. As in Section~\ref{subsec:conventions}, these estimates are justified first on Fourier truncations $|\xi'| \le N$, which converge in $C H^2$ on compact intervals by the short-time heat contraction; passing to the limit on finite coefficient sums establishes the weighted bounds. Finally, Cauchy--Schwarz using the remaining half-radius yields the square root of $\sum_{\xi'} \langle\xi'\rangle^{2j-4} e^{-c_3\sqrt{\tau}|\xi'|}$; dominating the polynomial excess over the summable power $\langle\xi'\rangle^{-2 - 1/5}$ by its maximum against the exponential proves~\eqref{eq:ms-bounds}.
\end{proof}

Set
\[
  a_* = a_1\sqrt{\tau}, \qquad 0 < a_1 \ll 1,
\]
with $a_1 \le a_0$ chosen small enough that $|\Ima Z_a| \le c_3\sqrt{\tau}/8$ for all $0 \le a \le a_*$. We allow a real piecewise smooth contour height $a(t) \in [0, a_*]$ starting at $a(t') = 0$. In formulas on the contour, the wave symbols $q, \eta, v, w$ denote the half-density pullbacks $F_a$ of the physical variables, while mean coefficients such as $s, s_z, C, S$ denote their compositions with $Z_a$ (without a half-density), with subscripts denoting derivatives taken \emph{before} composition. To avoid ambiguity, write $C_a = C(Z_a)$ and $S_a = S(Z_a)$; unadorned $C, S$ inside norms and weights remain the real functions $\cos y, \sin y$. Write $\partial = (ik, L_a, \partial_z)$ and $D_a = h^2 - L_a^2$. Formula~\eqref{eq:reconstruct} continues to hold with $\partial_y, D$ replaced by $L_a, D_a$, because $L_a F_a f = F_a \partial_y f$ respects products with a single wave factor. At fixed $k$, norms sum squares over $\ell$, $|f|_j$ continues to use the real operator $D$, and $\nabla_k = (ik, \partial_y, \partial_z)$, so $\|\nabla_k f\| = |f|_1$.

To justify differentiating along the moving contour rigorously: at fixed $\nu, T, k$, solve the projected linear velocity equation by heat iteration. By Lemma~\ref{lem:analytic-mean}, the non-heat operator maps $H^2$ to $H^1$ with a finite bound also under an exponential Fourier weight $e^{r(t)|\xi'|}$ for $r(t) \le c_3\sqrt{\tau}/2$. Take $r(t)$ to be a Lipschitz multiple of the running maximum of $a(t)$ exceeding $2\sup_y|\Ima Z_{a(t)}|$ whenever $a(t) > 0$ (shrinking $a_1$ if needed). Differentiating $r(t)$ costs half a diffusion term plus $K(r')^2/\nu$ times the energy; finite-dimensional Galerkin projection and passage to the limit as in Lemma~\ref{lem:analytic-mean} therefore yield finite weighted norms (no uniform bound from this step is needed). Strictly inside the analyticity radius, Fourier series and their spatial derivatives converge absolutely, time differentiation follows directly from the equation on compact subintervals with positive margin, and polynomial initial data with a small initial radius pass to general physical data by density. Consequently, differentiating a pullback on the moving contour adds exactly $a' iB_0$ on the right-hand side, and~\eqref{eq:reconstruct} with $D_a^{-1}$ follows by applying $D_a$ and using its invertibility from Lemma~\ref{lem:contour-map}.

\subsection{Exact contour equations and transport bounds}\label{subsec:contour-eqs}

With $P_m = \sum_{i,j=2,3} 2(\partial_i m_j)(\partial_j w_i)$ (coefficient derivatives taken before composition), define
\[
  N^m = m\cdot\partial' w + (0,\, w_2\partial_y m + w_3\partial_z m),
  \qquad \partial' = (L_a, \partial_z),
\]
and the roll fluxes
\[
  Q_m = D_a N^m_2 + L_a P_m, \qquad
  H_m = -\partial_z N^m_1 + ik N^m_3.
\]
Define also the streak forcing terms
\begin{equation}\label{eq:Qs-Hs}
  \begin{split}
    Q_s &= ik\bigl\{(s_{yy} - s_{zz})v - 2 s_z\partial_z v + 2 L_a(s_z w_3)\bigr\}, \\
    H_s &= s_z L_a v - s_{zy} v - s_y \partial_z v - s_{zz} w_3.
  \end{split}
\end{equation}
The linearized contour system is then
\begin{equation}\label{eq:contour-sys}
  \begin{split}
    q_t + \nu D_a q + ik C_a(1 - D_a^{-1})q + ik s q &= Q_s + Q_m + a' iB_0 q, \\
    \eta_t + \nu D_a\eta + ik(C_a + s)\eta &= i\ell S_a v + H_s + H_m + a' iB_0\eta,
  \end{split}
\end{equation}
where $i\ell S_a v$ in the second line means $S_a \partial_z v$. To verify~\eqref{eq:Qs-Hs}, note that the linearized streak pressure source is $2ik(s_y v + s_z w_3)$, expanding $-\Delta(s ik v)$ cancels $2ik s_y \partial_y v$, and in the vertical curl $-ik s_z w_1 - s_z \partial_z w_3 = s_z \partial_y v$; the roll terms are precisely the cross terms in~\eqref{eq:q-eta-sys}. Every estimate below allows either sign on all roll and streak errors.

In the equation for $f = V_a q$, the principal operators are $D^a$ and $H_a$ of Lemma~\ref{lem:contour-map}, and the moving-contour term combines with $\partial_t V_a$ to give $a' T f$ by the identity $V_a' + V_a iB_0 = T V_a$. Below, the negative-order norm $|\cdot|_{-1}$ equals the supremum of pairings against $|g|_1 \le 1$ by Fourier Cauchy--Schwarz.

\begin{lemma}[Transport, contour correction, and roll bounds]\label{lem:transport-roll}
Write $E = (k/h)\eta$, $J = \ell/h$, and $K_h = k/h$ as horizontal Fourier multipliers. Then
\begin{equation}\label{eq:roll-bounds}
  \begin{split}
    |v|_2 &\lesssim \|q\|, \qquad |v|_1 \lesssim |q|_{-1}, \\
    k\|w\| &\lesssim \|E\| + \|q\|, \qquad
    k|w|_1 \lesssim |E|_1 + |q|_1, \qquad
    k\|w_3\| \lesssim \|E\| + k|v|_1, \\
    |Q_m|_{-1} &\lesssim \fm_2(\|q\| + \|w\| + |w|_1), \\
    |H_m|_{-1} &\lesssim \fm_1(|w|_1 + \|w\|), \qquad
    \|K_h H_m\| \lesssim k\fm_1(|w|_1 + \|w\|).
  \end{split}
\end{equation}
With the coefficient bounds~\eqref{eq:ms-bounds}, split $s(Z_a(y), z) = s^r + s^c$ where $s^r = s(y, z)$ is the real streak before composition and $s^c = s(Z_a(y), z) - s^r$ is the contour correction. Put $P_q = I + \kappa M_*$ and $P_r = I + \kappa M_{*,0}$. The real transport satisfies
\begin{equation}\label{eq:real-transport}
  \begin{aligned}
    |\Rea(ik V_a s^r V_a^{-1} f,\, P_q f)|
      &\lesssim \fs_0\|f\|^2 + k\fs_1\|Sf\|\|f\|, \\
    |\Rea(ik s^r g,\, P_r g)|
      &\lesssim k\fs_1\|Sg\|\|g\|.
  \end{aligned}
\end{equation}
With identity tests ($\kappa = 0$), only the $\fs_0\|f\|^2$ term remains in the active bound and the passive pairing has zero real part. The contour correction satisfies
\begin{equation}\label{eq:contour-corr}
  \begin{aligned}
    |(ik V_a s^c V_a^{-1} f,\, P_q f)|
      &\lesssim k a\fs_1(\|Sf\| + |f|_{-1})\|f\|, \\
    |(ik s^c g,\, P_r g)|
      &\lesssim k a\fs_1\|Sg\|\|g\|,
  \end{aligned}
\end{equation}
and the same bounds hold with identity tests. Finally, for the full composed coefficient $s = s^r + s^c$,
\begin{equation}\label{eq:horiz-comm}
  k\|[K_h, s]\eta\| \lesssim \fs_1\|E\|, \qquad
  k\|[J, s]q\| \lesssim \fs_1\|q\|.
\end{equation}
\end{lemma}

\begin{proof}
The reconstruction estimates in~\eqref{eq:roll-bounds} follow from~\eqref{eq:reconstruct} and Lemma~\ref{lem:contour-map}, using $h \ge k$ and $w_3 = iE/h + i\ell L_a v/h^2$. For $Q_m$, differentiate $N^m_2$ once using $|v|_2 \lesssim \|q\|$ and bound $P_m$ in $L^2$. For $H_m$, the outer derivative costs at most one order and after $K_h$ at most $k$, completing~\eqref{eq:roll-bounds}.

For the passive pairing in~\eqref{eq:real-transport}, the linear-first inner-product convention yields the exact identity
\[
  2\Rea(ik s^r g,\, P_r g) = i\kappa k\bigl([M_{*,0}, s^r]g,\, g\bigr).
\]
Applying~\eqref{eq:Mstar0-comm} and~\eqref{eq:ms-bounds} gives $\|[M_{*,0}, s^r]g\| \lesssim \fs_1\|Sg\|$, proving the second line of~\eqref{eq:real-transport}. On the fixed-$k$ space, Lemmas~\ref{lem:contour-map}--\ref{lem:multipliers} and the bound $|u|_{-1} \le k^{-1}\|u\|$ imply
\[
  \|V_a - I\|_{2\to 2} + \|V_a^{-1} - I\|_{2\to 2} + \|P_q - P_r\|_{2\to 2} \lesssim k^{-1},
\]
because the order gain of $M(b) - M_0(b)$ integrates against $b^{\sigma - 1}$. Expanding $V_a s^r V_a^{-1} - s^r = (V_a - I)s^r V_a^{-1} + s^r(V_a^{-1} - I)$ and replacing $P_q$ by $P_r$ therefore costs $K\fs_0\|f\|^2$ (including the factor $k$), leaving only the passive commutator on $f$ and proving~\eqref{eq:real-transport}. Setting $\kappa = 0$ annihilates the commutator identically.

Along the contour path, $|s^c| \lesssim a|S|\fs_1$ by~\eqref{eq:ms-bounds} and Lemma~\ref{lem:contour-map}. Combining this with $\|S V_a^{-1} f\| \le \|Sf\| + K|f|_{-1}$ and the $L^2$ bounds on $V_a, P_q, P_r$ gives~\eqref{eq:contour-corr}. For incoming and outgoing spanwise frequencies $\ell', \ell$, we have $|h - h'| \le |\ell - \ell'|$, whence $k|K_h - K_{h'}|/K_{h'} \le |\ell - \ell'|$ and $k|J - J'| \le 2|\ell - \ell'|$. Summing by $\ell^2$ translation using~\eqref{eq:ms-bounds} (which bounds the $\ell^1$ sum over $\ell - \ell'$ of the $L^\infty_y$ norm of $\partial_z s$) proves~\eqref{eq:horiz-comm}.
\end{proof}

\section{Linear enhanced decay on the fixed contour}\label{sec:fixed-contour}

Fix $a = a_* = a_1\sqrt{\tau}$. Let $\chi$ be a smooth real cutoff equal to $1$ on $|S| \le 1/4$ and $0$ on $|S| \ge 1/2$ (constructed from the smooth step $e^{-1/t}\mathbf{1}_{t>0}$ divided by the sum with its reflection on $[0,1]$, evaluated at a rescaled affine function of $S^2$). Define
\begin{equation}\label{eq:fixed-vars}
  b = \chi\frac{S_a}{C_a}, \qquad
  \delta = \Bigl(\frac{\nu}{k}\Bigr)^{1/4}, \qquad
  \rho = (S^2 + D_0^2\delta^2)^{1/2}, \qquad
  r = \rho^{-1}(E + bJq), \qquad
  \mu = \epsilon_0 a,
\end{equation}
where $D_0 \ge 1$ is a large fixed constant and $\epsilon_0 > 0$ is a small fixed constant. Decrease $\nu_0$ if needed so that $D_0\delta \le 1$. Because $\chi$ is supported away from the zeros of $C_a$, all derivatives of $b$ through order $2$ are uniformly bounded and $|b| \lesssim |S|$. Direct differentiation gives $|\rho'| \le 1$ and $|\rho''| \lesssim 1/\rho$. The sign of the second summand in $r$ is dictated by the $-ik C_a v$ term inside $q_t$.

\begin{proposition}[Exponential decay on the fixed contour]\label{prop:fixed-decay}
On every interval with the fixed contour $a = a_*$,
\begin{equation}\label{eq:fixed-energy-decay}
  \frac{d}{dt}\bigl\{\cE(f) + \mu^2\cE_0(r)\bigr\}
  + c_4\bigl\{\cD_q^2 + \mu^2\cD_r^2\bigr\} \le 0,
\end{equation}
where $f = V_a q$ and
\[
  \begin{split}
    \cD_q &= \sqrt{\nu}\,|q|_1 + \sqrt{k}\,\delta\|q\|
      + \sqrt{ak}\,(\|Sq\| + |q|_{-1}), \\
    \cD_r &= \sqrt{\nu}\,|r|_1 + \sqrt{k}\,\delta\|r\|
      + \sqrt{ak}\,\|Sr\|.
  \end{split}
\]
By Lemma~\ref{lem:contour-map}, $\cD_q$ is equivalent to the same expression with $f$ in place of $q$. Setting
\[
  \cB = (\|f\|^2 + \mu^2\|r\|^2)^{1/2}, \qquad
  \cB_e = \bigl(\cE(f) + \mu^2\cE_0(r)\bigr)^{1/2} \asymp \cB,
\]
since $k\delta^2 = \sqrt{\nu k}$, the dissipation braces in~\eqref{eq:fixed-energy-decay} dominate $c_B\sqrt{\nu}\,\cB_e^2$ for a fixed $c_B > 0$. Consequently, $\cB_e^2$ decays at rate $c_5\sqrt{\nu}$ ($c_5 = c_4 c_B$) and $\cB_e$ decays at rate $(c_5/2)\sqrt{\nu}$, uniformly in $\tau$.
\end{proposition}

\begin{proof}
Applying $K_h$ and $bJ$ to~\eqref{eq:contour-sys} and factoring $\rho$ shows that, in addition to the passive principal operator $\partial_t + \nu D_a + ik(C_a + s)$, the right-hand side of the $r$-equation consists of
\begin{equation}\label{eq:r-rhs}
  \begin{split}
    &ik J(S_a - b C_a)v/\rho, \\
    &\nu[D_a, b]Jq/\rho - \nu[D_a, \rho]r/\rho, \\
    &\rho^{-1}\bigl\{K_h(H_s + H_m) + bJ(Q_s + Q_m)
      - ik[K_h, s]\eta - ikb[J, s]q\bigr\}.
  \end{split}
\end{equation}
The first line vanishes identically on $|S| \le 1/4$; performing this cancellation algebraically before estimating any pressure or vorticity term avoids a critical-layer loss.

We test the $q$ and $r$ equations using Lemma~\ref{lem:energy-coupling} with the multipliers $P_q, P_r$ of Lemma~\ref{lem:transport-roll}. The test vectors are $u_q = V_a^* P_q f$ and $u_r = P_r r$, with the $r$-pairing weighted by $\mu^2$. By Lemmas~\ref{lem:contour-map}--\ref{lem:multipliers} (including adjoint order gains), their order-$0$ and order-$1$ norms are controlled by those of $q, r$, and
\[
  \|S u_q\| + |u_q|_{-1} \lesssim \|Sq\| + |q|_{-1}, \qquad
  \|S u_r\| \lesssim \|Sr\|.
\]
The same bounds with multiplication by $\rho$ follow by adding $D_0\delta$ times the $L^2$ bounds. Writing $D_* = \cD_q + \mu\cD_r$, we record
\begin{equation}\label{eq:Dstar-table}
  \begin{aligned}
    \|q\| + \|u_q\| &\lesssim \frac{D_*}{\sqrt{k}\,\delta}, &
    \|r\| + \|u_r\| &\lesssim \frac{D_*}{\mu\sqrt{k}\,\delta}, \\
    \|\rho q\| + \|\rho u_q\| &\lesssim K_{D_0}\frac{D_*}{\sqrt{ak}}, &
    \|\rho r\| + \|\rho u_r\| &\lesssim K_{D_0}\frac{D_*}{\mu\sqrt{ak}}.
  \end{aligned}
\end{equation}
We estimate each group of error terms relative to $D_*^2$. Once chosen, $D_0, \epsilon_0, a_1$ are fixed and constants in subsequent steps may depend on them (except when selecting those constants themselves).

\medskip\noindent\emph{Step 1: Linear coupling and diffusion commutators.}
On the support of $S_a - b C_a$, both $1/\rho$ and $1/S$ are bounded independently of $D_0$. Since $\|v\| \lesssim |q|_{-1}$ and $\|S u_r\| \lesssim \|Sr\|$, the first line of~\eqref{eq:r-rhs} paired with $\mu^2 u_r$ costs at most $K(\mu/a)D_*^2 = K\epsilon_0 D_*^2$. Expanding the commutators of $D_a = h^2 - L_a^2$ in the second line of~\eqref{eq:r-rhs} bounds their $L^2$ norms by
\[
  K\nu\bigl\{(D_0\delta)^{-1}(|q|_1 + |r|_1) + (D_0\delta)^{-2}\|r\|\bigr\}.
\]
Pairing with $\mu^2 u_r$ and using $\sqrt{\nu} = \sqrt{k}\,\delta^2$ costs $K((1 + \mu)/D_0)D_*^2$. Choose $\epsilon_0$ sufficiently small and then $D_0$ sufficiently large so that these two contributions consume less than one quarter of the coercivity in~\eqref{eq:coercivity} (using $D_*^2 \le 2(\cD_q^2 + \mu^2\cD_r^2)$).

\medskip\noindent\emph{Step 2: Real transport, contour correction, and horizontal commutators.}
In~\eqref{eq:real-transport}, the active order-$0$ error costs $K\fs_0/\sqrt{\nu k} \lesssim c\tau k^{-1/2}$ relative to $D_*^2$, since $k\delta^2 = \sqrt{\nu k}$. For $u = f$ or $u = r$, factor the weighted commutator term as
\begin{equation}\label{eq:transport-factor}
  \begin{aligned}
    k\fs_1\|Su\|\|u\|
      &= \frac{\fs_1}{\sqrt{a\nu k}}\,(\sqrt{ak}\,\|Su\|)(\sqrt{\nu}\,k\|u\|), \\
    \frac{\fs_1}{\sqrt{a\nu k}}
      &\lesssim a_1^{-1/2} c\,\tau^{19/20 - 1/4} k^{-1/2}
       = a_1^{-1/2} c\,\tau^{7/10} k^{-1/2}.
  \end{aligned}
\end{equation}
Because $|u|_1 \ge k\|u\|$, both parenthesized factors are controlled by $\cD_q$ for $u = f$ and by $\cD_r$ for $u = r$ (with $\mu$ distributed evenly onto each factor in the $\mu^2$-weighted passive test). Young's inequality absorbs both terms uniformly for small $c$ at fixed $a_1$. For the contour correction~\eqref{eq:contour-corr}, the same factorization (including $\sqrt{ak}|f|_{-1}$ in the first factor) carries an extra factor $a$, so it is likewise absorbed.

For the two horizontal commutators in~\eqref{eq:r-rhs}, observe that $\rho^{-1}[K_h, s]\eta = [K_h, s](\eta/\rho)$ and $K_h(\eta/\rho) = r - (b/\rho)Jq$, with $b/\rho$ uniformly bounded. Estimate~\eqref{eq:horiz-comm} therefore bounds their sum (including the factor $k$) in $L^2$ by $K\fs_1(\|r\| + \|q\|)$. Pairing with $\mu^2 u_r$ costs at most $K(1 + \mu)\fs_1/\sqrt{\nu k} \lesssim c\tau^{19/20}k^{-1/2}$ relative to $D_*^2$.

\medskip\noindent\emph{Step 3: Streak forcing $Q_s$ and $H_s$.}
By~\eqref{eq:reconstruct}, \eqref{eq:Qs-Hs}, and $E = \rho r - bJq$, $Q_s$ decomposes into a zero-order part of $L^2$ norm at most
\[
  K(\fs_1 + \fs_2)(\|q\| + \|r\|)
\]
and derivative terms which, after factoring out $\rho$, have $L^2$ norm at most $K\fs_1(|q|_1 + |r|_1)$. Indeed, $k|v|_1 \lesssim \|q\|$, while in $k L_a w_3$ the $v$-part is bounded by $K|v|_2 \lesssim \|q\|$ and the $\eta$-part is $i(k/h)L_a E$, where differentiating $\rho$ or $b$ produces bounded multipliers. In the $q$-test move $\rho$ onto $u_q$; in the $r$-test $bJ/\rho$ commutes with $\rho$ and is bounded. By~\eqref{eq:Dstar-table}, this yields relative costs
\begin{equation}\label{eq:Qs-costs}
  K_{D_0}\biggl(\frac{\fs_1 + \fs_2}{\mu\sqrt{\nu}}
    + \frac{\fs_1}{\mu\sqrt{a\nu}}\biggr).
\end{equation}
For $H_s$, every $v$-term (including the $v$-part of $w_3$) divided by $\rho$ has $L^2$ norm at most $K(\fs_1 + \fs_2)|q|_{-1}/\delta$, while the $E$-part of $w_3$ costs $K\fs_2(\|r\| + \|q\|)$. Pairing with $\mu^2 u_r$ and using $k\delta^2 = \sqrt{\nu k}$ gives relative cost at most $K(\fs_1 + \fs_2)(1 + \mu/\sqrt{a})/\sqrt{\nu}$.

In~\eqref{eq:Qs-costs}, the single ratio $\fs_2/(\mu\sqrt{\nu})$ would lose a small power of $\tau$ under the coarse bound~\eqref{eq:ms-bounds}. Inspecting the zero-order part of $Q_s$ in~\eqref{eq:Qs-Hs}, only $2ik s_{zy} w_3$ pairs $\fs_2$ with $r$: its $r$-component is $s_{zy}$ times a bounded horizontal multiplier applied to $\rho r$. Moving $\rho$ onto $u_q$ in the $q$-test---and writing $\rho^{-1} b J(\rho\,\cdot) = \rho\,(b/\rho)J(\cdot)$ to shift $\rho$ onto $u_r$ in the $r$-test (using $\|\rho u_r\| \lesssim K_{D_0} D_*/(\mu\sqrt{ak})$ from~\eqref{eq:Dstar-table})---replaces $\fs_2/(\mu\sqrt{\nu})$ by
\[
  K_{D_0}\frac{\fs_2}{\mu\sqrt{\nu}}\frac{\delta}{\sqrt{a}}.
\]
All other $\fs_2$ contributions cost at most $K\fs_2/\sqrt{\nu}$ because the $r$-test carries $\mu^2$. Substituting $\fs_1 \lesssim c\sqrt{\nu}\,\tau^{19/20}$ and $\fs_2 \lesssim c\sqrt{\nu}\,\tau^{9/20}$ gives $\fs_1/(\mu\sqrt{a\nu}) \lesssim c\tau^{1/5}$ and
\[
  \frac{\fs_2}{\mu\sqrt{\nu}}\frac{\delta}{\sqrt{a}}
  \lesssim c\,\nu^{1/4}\tau^{-3/10} \le c\,\nu^{4/25},
\]
confirming uniform smallness for the entire streak contribution.

\medskip\noindent\emph{Step 4: Roll forcing $Q_m$ and $H_m$.}
By~\eqref{eq:roll-bounds} and~\eqref{eq:fixed-vars}, $|w|_1 \lesssim (|q|_1 + |r|_1)/k$. Pairing $Q_m$ against $u_q$ and $\mu^2(\bar b/\rho)J u_r$ costs at most $K_{D_0}\fm_2(\nu\mu)^{-1} D_*^2$, because $|(\bar b/\rho)J u_r|_1 \lesssim |u_r|_1 + \delta^{-1}\|u_r\| \lesssim \cD_r/\sqrt{\nu}$ by~\eqref{eq:Dstar-table} and the analogous bound for $\cD_r$ alone. For $K_h H_m/\rho$, the last inequality of~\eqref{eq:roll-bounds} paired with $\mu^2 u_r$ (using $\sqrt{\nu}\sqrt{k}\,\delta^2 = \nu$) costs $K\fm_1/\nu \lesssim c\,\nu^{1/2}\tau^{-1/20} \le c\,\nu^{97/200}$ relative to $D_*^2$. The larger ratio satisfies $K\fm_2/(\nu\mu) \lesssim c\,\nu^{1/2}\tau^{-21/20} \le c\,\nu^{37/200}$, which is also uniformly small because $\tau \ge \nu^{3/10}$.

Choosing $c > 0$ sufficiently small after fixing $a_1, \epsilon_0, D_0$ absorbs every error term and establishes~\eqref{eq:fixed-energy-decay}.
\end{proof}

\section{Moving contour and return to physical coordinates}\label{sec:moving}

\begin{lemma}[Moving-contour energy estimate]\label{lem:moving}
Define
\[
  G = \nu^{1/6}\tau^{3/10}, \qquad
  \cN^2 = \|f\|^2 + G^2 k^2\|\eta\|^2 + G^4|\eta|_1^2.
\]
For every piecewise smooth path satisfying $0 \le a(t) \le a_*$ and $|a'(t)| \le c_6\sqrt{\nu a(t)}$ with $c_6 > 0$ sufficiently small, the solution of~\eqref{eq:contour-sys} obeys
\begin{equation}\label{eq:moving-est}
  (\cN^2)' + c_7\nu\bigl(|q|_1^2 + G^2 k^2|\eta|_1^2 + G^4|\eta|_2^2\bigr)
  \le K G\,\cN^2.
\end{equation}
\end{lemma}

\begin{proof}
We apply identity tests ($\kappa = 0$) to $f$, $\eta$, and $\nabla_k\eta$ with the weights $1$, $G^2 k^2$, and $G^4$. Beyond diffusion, \eqref{eq:Ha-coercive} provides the positive dissipation lower bound
\[
  c_1 a k\bigl(Y(f)^2 + G^2 k^2\|S\eta\|^2 + G^4\|S\nabla_k\eta\|^2\bigr).
\]
For the differentiated diffusion one may test directly against $D\eta$ since $\|D_a - D\|_{|\cdot|_2 \to L^2} = O(a)$. Commuting $\nabla_k$ past $ik C_a$ produces a source of norm at most $Kk\|\eta\|$ in the differentiated equation. The moving-contour term $a' T f$ or $a' iB_0\eta$ has pairing at most $K|a'|(|u|_1\|Su\| + \|u\|^2)$ for each tested variable $u$, using boundedness of $T - T_0$ in the active case and $[\partial_y, B_0] = C\partial_y - S/2$ in the differentiated passive case (which adds $K|a'|\,|\eta|_1^2$). When $a > 0$, the product $|a'|\,|u|_1\|Su\|$ has coefficient at most $K c_6/\sqrt{k}$ against $\sqrt{\nu}\,|u|_1$ and $\sqrt{ak}\,\|Su\|$, absorbed by choosing $c_6$ small relative to the principal coercivity constants; when $a = 0$, $a' = 0$. The remaining $K|a'|\|u\|^2$ term is $O(G)\cN^2$ since $|a'| \lesssim \sqrt{\nu}$ and $\sqrt{\nu}/G \le \nu^{73/300}$.

With $\kappa = 0$, estimate~\eqref{eq:real-transport} leaves only the active conjugation error $K\fs_0\|f\|^2 \lesssim c G\|f\|^2$ (since $\fs_0/G \lesssim c\,\nu^{1/3}\tau^{7/10}$), while the real scalar transport on $\eta$ and on each component of $\nabla_k\eta$ is purely skew-symmetric. Differentiating the composed streak adds a source of norm at most $Kk\fs_1\|\eta\|$ since $J_a$ is bounded. For $a > 0$, the contour correction~\eqref{eq:contour-corr} has relative coefficient
\[
  K\frac{\sqrt{a}\,\fs_1}{\sqrt{\nu k}}
  \lesssim c\sqrt{a/k}\,\tau^{19/20}
\]
against $\sqrt{ak}\,Y(u)$ and $\sqrt{\nu}\,k\|u\|$ (with $Y_0$ in passive tests), and vanishes identically at $a = 0$; hence it is absorbed along the entire contour without dividing by $a$ at zero.

From~\eqref{eq:ms-bounds} and $\nu^{3/10} \le \tau \le 1$, we obtain the uniform bounds (up to fixed constants):
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Ratio & After substitution & Uniform bound \\
\midrule
$\fs_1 / G^3$ & $c\,\tau^{1/20}$ & $c$ \\
$\fs_2 / G^2$ & $c\,\nu^{1/6}\tau^{-3/20}$ & $c\,\nu^{73/600}$ \\
$\fs_3 / G$ & $c\,\nu^{1/3}\tau^{-7/20}$ & $c\,\nu^{137/600}$ \\
$\fm_2 / \nu$ & $c\,\nu^{1/2}\tau^{-11/20}$ & $c\,\nu^{67/200}$ \\
$\fm_2^2 / (\nu G^5)$ & $c^2\,\nu^{7/6}\tau^{-13/5}$ & $c^2\,\nu^{29/75}$ \\
\bottomrule
\end{tabular}
\end{center}
By~\eqref{eq:reconstruct} (using $k/h \le 1$ and orders $1, 2, 3$ of $D_a^{-1}q$),
\[
  k\|w\| \lesssim \|q\| + \|\eta\|, \qquad
  k|w|_1 \lesssim \|q\| + |\eta|_1, \qquad
  k|w|_2 \lesssim |q|_1 + |\eta|_2.
\]
Consequently, expanding $L_a(s_z w_3)$ in~\eqref{eq:Qs-Hs} and applying the reconstruction bounds gives
\[
  \begin{split}
    \|Q_s\| &\lesssim (\fs_1 + \fs_2)\|q\| + \fs_2\|\eta\| + \fs_1|\eta|_1, \\
    k\|i\ell S_a v + H_s\| &\lesssim (1 + \fs_2)\|q\| + \fs_2\|\eta\|, \\
    |i\ell S_a v + H_s|_1 &\lesssim (1 + \fs_3)\|q\| + \fs_3\|\eta\| + \fs_2|\eta|_1.
  \end{split}
\]
Using $\|q\| \lesssim \cN$, $\|\eta\| \le \cN/(Gk)$, and $|\eta|_1 \le \cN/G^2$, the three right-hand sides weighted by $1, G, G^2$ and divided by $\cN$ are bounded by fixed multiples of
\[
  G^2 + G/k + G, \qquad G + G^2/k, \qquad G^2 + G^2/k + G^2,
\]
respectively, all of which are $O(G)$ since $G \le 1$ and $k > 1$. Likewise, the derivative commutator cost $G^2 k(1 + \fs_1)\|\eta\|$ is at most $K G\,\cN$.

Finally, $|Q_m|_{-1} + k|H_m|_{-1} \lesssim \fm_2 G^{-2}\cN$ by~\eqref{eq:roll-bounds} and the reconstruction above. In the differentiated $\eta$-test, $H_m$ is integrated by parts using
\[
  \|H_m\| \lesssim |N^m|_1 \lesssim \fm_2(|q|_1 + |\eta|_2),
\]
costing $K\fm_2 G^4(|q|_1 + |\eta|_2)|\eta|_2$, which is absorbed by diffusion since $G \le 1$ and $\fm_2 \ll \nu$. The $Q_m$ and undifferentiated $H_m$ pairings together cost at most $K\fm_2 G^{-2}\cN(|q|_1 + Gk|\eta|_1)$ (using $|V_a^* f|_1 \lesssim |q|_1$); absorbing into a small fraction of the diffusion leaves $K(\fm_2^2/(\nu G^4))\cN^2 \lesssim K G\,\cN^2$ by the last row of the table. This establishes~\eqref{eq:moving-est} with a fixed $c_7 > 0$.
\end{proof}

\begin{proposition}[Physical linear propagator]\label{prop:propagator}
Let $\cU(t, t')$ denote the linear velocity evolution of Section~\ref{sec:comparison} on $[T, 2T]$, acting on solenoidal zero-streamwise-average fields. There exists $d_1 > 0$, independent of $T$ and $\nu$, such that for every $\zeta > 0$, after shrinking $\nu_0$ depending on $\zeta$, for $j \in \{1, 2\}$ and all $0 < l = t - t' \le T$,
\begin{equation}\label{eq:propagator}
  \|\cU(t, t')g\|_{H^2}
  \le \bigl(1 + l^{-(2-j)/2}\bigr)\exp(\zeta\sqrt{\nu}\,T - d_1\sqrt{\nu}\,l)\,\|g\|_{H^j}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: Real evolution and high streamwise modes.}
By~\eqref{eq:ms-bounds}, the third-order comparison-mean bounds satisfy $\fs_3 \lesssim c\sqrt{\nu}\,\tau^{-1/20} \le c\,\nu^{97/200}$ and $\fm_3 \lesssim c\,\nu^{3/2}\tau^{-21/20} \le c\,\nu^{237/200}$, so the background and all its derivatives through order $3$ are uniformly bounded. Differentiating the projected linear velocity equation through order $i \in \{1, 2\}$ with multinomial weights of $(1 + |\xi|^2)^i$, pressure drops out by divergence, the principal real transport is skew-symmetric, and every remaining term involves at most $i$ derivatives of $w$. Setting $U_i = \|w\|_{H^i}^2$ gives
\[
  U_i' + \nu\|\nabla w\|_{H^i}^2 \le K U_i.
\]
On intervals of length $l \le 3$, this yields $H^2 \to H^2$ norm at most $e^{3K/2}$. For $H^1$ data, integrating $i = 1$ on the first half $[t', t' + l/2]$, using $U_2 \le 2\|\nabla w\|_{H^1}^2$ (as $k > 1$), and restarting the $i = 2$ bound from a point with at most average $U_2$ gives operator norm at most $K'(\nu l)^{-1/2}$. For high streamwise frequencies $k > \nu^{-1}$, shrink $\nu_0$ so that $K \le \nu k^2/4$; then
\[
  U_i' + \frac{\nu k^2}{4}U_i + \frac{\nu}{2}\|\nabla w\|_{H^i}^2 \le 0,
\]
and the same argument with integrating factor $e^{\nu k^2(t-t')/4}$ holds for every $l > 0$ with decay factor $e^{-\nu k^2 l/8}$ and the same short-time smoothing cost.

\medskip\noindent\emph{Step 2: Contour ascent and entry into the fixed energy.}
Assume now $1 < k \le \nu^{-1}$, first with $H^2$ initial data. At $a = a_*$, we have $\delta^{-1} \le \nu^{-1/2}$, $\mu^{-1} \lesssim \nu^{-3/20}$, and $G^{-1} \le \nu^{-77/300}$ (since $1/6 + 9/100 = 77/300$). Define the travel time
\[
  L_* = \frac{2\sqrt{a_*}}{c_6\sqrt{\nu}} = \frac{2\sqrt{a_1}}{c_6}\,\nu^{-1/2}\tau^{1/4}.
\]
The quadratic profile $a(u) = a_*(u/L_*)^2$ on $[0, L_*]$ and its time-reversal satisfy $|a'| = c_6\sqrt{\nu a}$. Whenever $l \ge 2L_* + 5$, ascend over $[t', t' + L_*]$, hold $a = a_*$, and descend over a length-$L_*$ interval leaving between $1$ and $3$ time units on the real contour at the end. By~\eqref{eq:moving-est}, each moving piece multiplies $\cN$ by at most $e^{K G L_*/2}$, and initially $\cN(t') \lesssim \|w(t')\|_{H^2}$ because $q = \Delta w_2$, $k\|\eta\| \le |\eta|_1$, and $G \le 1$.

At the top of the ascent ($a = a_*$), \eqref{eq:fixed-vars} gives $\rho \ge D_0\delta$, $|b|/\rho \lesssim 1$, and $|J|, |K_h| \le 1$, so the $Jq$ component of $r$ incurs no inverse power of $\delta$. Using $\|q\| \asymp \|f\|$, $\mu \le 1$, and $G k\|\eta\| \le \cN$, we obtain the entry conversion
\begin{equation}\label{eq:entry-conversion}
  \begin{aligned}
    \cB_e \asymp \cB
    &\lesssim \|f\| + \mu\|q\| + \frac{\mu}{D_0\delta}\|E\| \\
    &\lesssim \biggl(1 + \frac{\mu}{G k\delta}\biggr)\cN,
    \qquad
    \frac{\mu}{G k\delta}
    = \epsilon_0 a_1\,\nu^{-5/12}\tau^{1/5} k^{-3/4}
    \le \epsilon_0 a_1\,\nu^{-5/12},
  \end{aligned}
\end{equation}
since $1/6 + 1/4 = 5/12$, $1/2 - 3/10 = 1/5$, and $k\delta = \nu^{1/4}k^{3/4}$. Hence the logarithm of the entry conversion factor is at most $K + (5/12)|\log\nu|$.

\medskip\noindent\emph{Step 3: Descent and return smoothing.}
Evolve on the fixed contour $a = a_*$ through the window $[t_0, t_0 + 2]$, where $t_0 = t - L_* - 3$, and set $B_* = \cB_e(t_0)$. Proposition~\ref{prop:fixed-decay} yields
\[
  B_* \le e^{-(c_5/2)\sqrt{\nu}(l - 2L_* - 3)}\cB_e(t' + L_*), \qquad
  \nu\int_{t_0}^{t_0 + 2}\bigl(|q|_1^2 + \mu^2|r|_1^2\bigr)\,du \le \frac{B_*^2}{c_4}.
\]
In the first half-unit $[t_0, t_0 + 1/2]$, choose a time $t_a$ with $|q(t_a)|_1 + \mu|r(t_a)|_1 \le 2(c_4\nu)^{-1/2}B_*$. Because $h E = k\eta$ and $\rho, b$ have uniformly bounded first derivatives,
\[
  \|\eta(t_a)\| \le k^{-1}|E(t_a)|_1
  \lesssim k^{-1}\bigl(|r(t_a)|_1 + |q(t_a)|_1\bigr)
  \lesssim k^{-1}\nu^{-1/2}(1 + \mu^{-1})B_*,
\]
spending one derivative to invert $K_h$ uniformly in $\ell$. On $[t_a, t_0 + 2]$, test the $\eta$-equation in~\eqref{eq:contour-sys} directly against $\eta$:
\[
  (\|\eta\|^2)' + c_8\nu|\eta|_1^2 \le K(\|\eta\|^2 + \|q\|^2), \qquad c_8 > 0.
\]
Indeed, the passive real transport vanishes by~\eqref{eq:real-transport} with $\kappa = 0$, the contour correction~\eqref{eq:contour-corr} is absorbed by~\eqref{eq:Ha-coercive} and diffusion as in Lemma~\ref{lem:moving}, the $i\ell S_a v + H_s$ source costs $K(\|q\| + \|\eta\|)$, and the roll term satisfies $|H_m|_{-1} \lesssim \fm_1(\|q\| + |\eta|_1)$ with $\fm_1 \ll \nu$. Since $\|q\| \lesssim B_*$ throughout $[t_0, t_0 + 2]$, integrating over at most $2$ time units gives
\[
  \sup_{[t_a, t_0 + 2]}\|\eta\|^2 + \nu\int_{t_a}^{t_0 + 2}|\eta|_1^2\,du
  \lesssim \nu^{-1}(1 + \mu^{-1})^2 B_*^2.
\]
The last half-unit $[t_0 + 3/2, t_0 + 2]$ therefore contains a time $t_b$ satisfying
\[
  \cN(t_b) \lesssim B_* + G|\eta(t_b)|_1
  \lesssim \nu^{-1}(1 + \mu^{-1})B_*
  \lesssim \nu^{-23/20} B_*,
\]
using $k\|\eta\| \le |\eta|_1$ and $G \le 1$. Begin the contour descent at $t_b$ on the same analytic solution (as justified in Section~\ref{sec:comparison}). Upon returning to $a = 0$ at $t_b + L_*$, formula~\eqref{eq:reconstruct} gives $\|w\|_{H^1} \lesssim \|q\| + |\eta|_1 \lesssim G^{-2}\cN$. Real smoothing over the remaining time $t - t_b - L_* \in [1, 3]$ then reaches $H^2$ at cost $K\nu^{-1/2}$.

\medskip\noindent\emph{Step 4: Short intervals and total logarithmic budget.}
If $l \le 2$, apply the real evolution bound of Step~1 directly. If $2 < l < 2L_* + 5$, keep $a \equiv 0$, apply~\eqref{eq:moving-est} up to $t - 1$, recover $H^1$ via $G^{-2}\cN$, and apply one unit of real smoothing at total cost at most $K\nu^{-1/2}G^{-2}e^{K G(2L_* + 4)/2}$. For $H^1$ initial data and $l > 2$, spend the first unit $[t', t' + 1]$ on real smoothing (cost $K'\nu^{-1/2}$) and apply the $H^2$ bound on the remaining length $l - 1$.

Set $d_1 = \min(c_5/4, 1/8)$. The total time excluded from fixed-contour exponential decay is at most $2L_* + 6$ (including initial smoothing if $j = 1$), and the high-mode decay rate $\nu k^2/8$ exceeds $d_1\sqrt{\nu}$. Apart from the short-time factor $1 + l^{-(2-j)/2}$ in~\eqref{eq:propagator}, the accumulated polynomial loss in $\nu^{-1}$ has total exponent at most
\[
  \underbrace{\frac{5}{12}}_{\text{entry}}
  + \underbrace{\frac{23}{20}}_{\text{departure}}
  + \underbrace{2\cdot\frac{77}{300}}_{G^{-2}}
  + \underbrace{\frac{1}{2} + \frac{1}{2}}_{\text{two real smoothings}}
  = \frac{77}{25} < 4.
\]
Estimate~\eqref{eq:propagator} therefore holds provisionally with $\zeta\sqrt{\nu}\,T$ replaced by
\[
  K + 4|\log\nu| + K G L_* + d_1\sqrt{\nu}(2L_* + 6),
\]
where $K$ is uniform since $G \le 1$. Because $\sqrt{\nu}\,L_* = (2\sqrt{a_1}/c_6)\tau^{1/4} \le 2\sqrt{a_1}/c_6$ and $\sqrt{\nu}\,T \ge \tau/\sqrt{\nu} \ge \nu^{-1/5}$, dividing the constant and logarithmic terms by $\sqrt{\nu}\,T$ gives $O(\nu^{1/5}(1 + |\log\nu|)) = o(1)$, while the travel-time ratio obeys
\[
  \frac{G L_*}{\sqrt{\nu}\,T}
  \le \frac{2\sqrt{a_1}}{c_6}\,\nu^{1/6}\tau^{3/10 + 1/4 - 1}
  \lesssim \nu^{1/6 - (3/10)(9/20)} = \nu^{19/600}.
\]
Decreasing $\nu_0$ depending on $\zeta$ forces the entire ratio below $\zeta$, proving~\eqref{eq:propagator} mode by mode. Although the intermediate switching times $t_a, t_b$ may depend on $k$, the resulting physical-endpoint bound is uniform in $k$ and sums in $\ell^2$ over all nonzero streamwise modes.
\end{proof}

\section{Closing the nonlinear dyadic induction}\label{sec:induction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $d = \min(d_0, d_1)/10 > 0$ and invoke Proposition~\ref{prop:propagator} with $\zeta = d/20$; this fixes the smallness threshold $\nu_0$ in~\eqref{eq:propagator} once and for all doubling intervals. Abbreviate $\lambda = \sqrt{\nu}$. At each dyadic endpoint $T = 2^j T_*$ ($j = 0, 1, 2, \dots$), our induction hypotheses are
\begin{equation}\label{eq:ind-hyp}
  \begin{gathered}
    \|w(t)\|_{H^2} \le \varepsilon\exp(-d\lambda t) \quad (T_*/2 \le t \le T), \qquad
    \|w(T)\|_{H^2} \le \varepsilon\exp(-2d\lambda T), \\
    \|F\|_{L^2(0,T;H^1)} \le \frac{\varepsilon\sqrt{\nu}}{2}.
  \end{gathered}
\end{equation}
For $j = 0$ ($T = T_*$), \eqref{eq:ind-hyp} follows from Proposition~\ref{prop:initial}: since $\lambda T_* = \nu^{-1/5}$, on $[T_*/2, T_*]$ the ratio of the $H^2$ wave bound in~\eqref{eq:initial-bounds} to $\varepsilon e^{-2d\lambda t}$ is at most $\nu^{-3/4 - 1/300} e^{-4d\nu^{-1/5}} \to 0$ as $\nu_0 \downarrow 0$. The case $\varepsilon = 0$ is trivial by uniqueness.

Assume~\eqref{eq:ind-hyp} holds at $T = 2^j T_*$, and suppose on $[T, t_{\mathrm{cur}}] \subset [T, 2T]$ we have the bootstrap inequality
\[
  \|w(t)\|_{H^2} \le 2\varepsilon\exp\Bigl(-\frac{7}{4}d\lambda t\Bigr).
\]
This holds strictly at $t = T$ by~\eqref{eq:ind-hyp}, and implies the weaker envelope $\|w(t)\|_{H^2} \le \varepsilon e^{-d\lambda t}$ on $[T, t_{\mathrm{cur}}]$ because $2e^{-3d\nu^{-1/5}/4} \le 1$ for small $\nu_0$. By Section~\ref{subsec:conventions}, $\|F(t)\|_{H^1} \lesssim \|w(t)\|_{H^2}^2$. Integrating this envelope from any $u \ge T_*/2$ up to $t_{\mathrm{cur}}$ gives
\[
  \|F\|_{L^2(u, t_{\mathrm{cur}}; H^1)}
  \le K\varepsilon^2 (4d\lambda)^{-1/2} e^{-2d\lambda u}.
\]
At $u = T_*$, the ratio of this tail to $\varepsilon\sqrt{\nu}$ is $O_d(c\,\nu^{3/4} e^{-2d\nu^{-1/5}}) \le 1/4$; combining with~\eqref{eq:initial-bounds} verifies $\|F\|_{L^2(0, t_{\mathrm{cur}}; H^1)} \le \varepsilon\sqrt{\nu}/2$ without accumulating a fixed allowance across doublings. Hence Lemma~\ref{lem:mean-bounds} holds through $t_{\mathrm{cur}}$.

To measure the error from freezing the wave forcing, we compare the actual streamwise mean with the forcing-free comparison mean of Section~\ref{sec:comparison} started at $T/2$, and write their difference as $(s^d, m^d)$. We claim that on $[T/2, t_{\mathrm{cur}}]$,
\begin{equation}\label{eq:mean-diff}
  \sup_{T/2 \le t \le t_{\mathrm{cur}}}\bigl(\|s^d(t)\|_{H^2} + \|m^d(t)\|_{H^2}\bigr)
  \lesssim \nu^{-3}\|F\|_{L^2(T/2, t_{\mathrm{cur}}; H^1)}
  \lesssim_d \nu^{-4}\varepsilon^2 \exp(-d\lambda T).
\end{equation}
Subtracting~\eqref{eq:mean-sys} for the two flows, both $m^d$ and $s^d$ have zero spatial integral and vanish at $T/2$. In the roll difference equation, the advection difference costs $K\varepsilon\|m^d\|_{H^2}$ in $H^1$; using the spectral gap as in Lemma~\ref{lem:mean-bounds} yields $\sup\|m^d\|_{H^2} + \sqrt{\nu}\|m^d\|_{L^2 H^3} \lesssim \nu^{-1/2} B$, where $B = \|F\|_{L^2(T/2, t_{\mathrm{cur}}; H^1)}$. In particular $\|m^d\|_{L^2 H^2} \lesssim \nu^{-1} B$. In the streak difference equation, the transport difference costs $K\varepsilon\|s^d\|_{H^2} + K(\varepsilon/\nu)\|m^d\|_{H^2}$ in $H^1$; absorbing the first term into the gap and grouping the lift-up term $S m^d_2$ with the second gives
\[
  \sup\|s^d\|_{H^2} \lesssim \nu^{-1/2}\bigl(1 + (1 + \varepsilon/\nu)\nu^{-1}\bigr)B
  \lesssim \nu^{-3/2} B \le \nu^{-3} B,
\]
since $\varepsilon/\nu \le c\sqrt{\nu}$. Setting $u = T/2$ in the forcing tail yields $B \lesssim_d \nu^{-1/4}\varepsilon^2 e^{-d\lambda T}$, and $3 + 1/4 \le 4$ establishes~\eqref{eq:mean-diff}.

In the wave equation, the nonlinear remainder relative to the comparison linearization of Section~\ref{sec:comparison} is the solenoidal nonzero-mode projection of
\[
  R_{\mathrm{nl}} = -w\cdot\nabla w - (s^d, m^d)\cdot\nabla w - w\cdot\nabla(s^d, m^d).
\]
By Section~\ref{subsec:conventions} and~\eqref{eq:mean-diff}, for every $s' \in [T, t_{\mathrm{cur}}]$ (using $\varepsilon \le 1$),
\begin{equation}\label{eq:wave-rem}
  \|R_{\mathrm{nl}}(s')\|_{H^1}
  \lesssim_d \nu^{-4}\varepsilon^2\Bigl(\exp\Bigl(-\frac{7}{2}d\lambda s'\Bigr)
    + \exp\Bigl(-d\lambda T - \frac{7}{4}d\lambda s'\Bigr)\Bigr).
\end{equation}
By Duhamel's formula (verified by substituting the heat integral equation for $\cU$ into the time integral of the propagated source, interchanging integrals via the local $H^1 \to H^2$ heat bound $K(1 + (\nu l)^{-1/2})$ together with~\eqref{eq:propagator}, and invoking uniqueness of the heat integral equation from Section~\ref{subsec:conventions}),
\[
  w(t) = \cU(t, T)w(T) + \int_T^t \cU(t, s')\,\Proj_{\ne} R_{\mathrm{nl}}(s')\,ds'.
\]
For either exponential in~\eqref{eq:wave-rem}, we rewrite the exponent at $s'$ in terms of $t$ by spending at most $(7/2)d\lambda(t - s')$ from the propagator decay $d_1\lambda(t - s')$. Setting $\mu_d = (d_1 - 7d/2)\lambda \ge (13d/2)\lambda$ and substituting $\sqrt{\mu_d l}$ in the singular part yields
\[
  \int_0^\infty (1 + l^{-1/2})e^{-\mu_d l}\,dl = \mu_d^{-1} + \sqrt{\pi/\mu_d} \lesssim_d \nu^{-1/2},
\]
so the inhomogeneous source incurs at most $\nu^{-4 - 1/2} \le \nu^{-5}$ up to a constant depending on $d$. Since the homogeneous factor in~\eqref{eq:propagator} for $j = 2$ is $2$, we obtain for all $t \in [T, t_{\mathrm{cur}}]$:
\[
  \begin{split}
    \|w(t)\|_{H^2} \le{} &2\varepsilon\exp\bigl(\zeta\lambda T - 2d\lambda T - d_1\lambda(t - T)\bigr) \\
    &+ K_d\nu^{-5}\varepsilon^2\exp(\zeta\lambda T)
      \Bigl(\exp\Bigl(-\frac{7}{2}d\lambda t\Bigr)
        + \exp\Bigl(-d\lambda T - \frac{7}{4}d\lambda t\Bigr)\Bigr).
  \end{split}
\]
Writing $x = t/T \in [1, 2]$ and measuring decay exponents in units of $d\lambda T$, the lower-bound rates $R(x)$ before the common loss $1/20$ have affine running margins with nonnegative slopes (since $d_1/d \ge 10$ and $\zeta/d = 1/20$), attaining their minima at $x = 1$:
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Contribution & $R(x)$ & $\min_{1\le x\le 2}\bigl(R(x) - \tfrac{1}{20} - \tfrac{7}{4}x\bigr)$ & $R(2) - \tfrac{1}{20} - 4$ \\
\midrule
Initial wave & $2 + 10(x - 1)$ & $1/5$ & $159/20$ \\
Wave product & $7x/2$ & $17/10$ & $59/20$ \\
Mean difference & $1 + 7x/4$ & $19/20$ & $9/20$ \\
\bottomrule
\end{tabular}
\end{center}
The smallest of all six margins is $1/5$. Consequently, the ratio of $\|w(t)\|_{H^2}$ to either the running target $\varepsilon e^{-7d\lambda t/4}$ on $[T, t_{\mathrm{cur}}]$ or the doubling target $\varepsilon e^{-4d\lambda T}$ at $t = 2T$ is at most
\[
  \bigl(2 + 2K_d\nu^{-5}\varepsilon\bigr)\exp\Bigl(-\frac{1}{5}d\nu^{-1/5}\Bigr),
\]
which tends to zero uniformly in $T$ as $\nu_0 \downarrow 0$. This strictly closes the bootstrap on $[T, 2T]$ and advances~\eqref{eq:ind-hyp} to $2T$. Continuity, Lemma~\ref{lem:mean-bounds}, and the continuation principle of Section~\ref{subsec:conventions} preclude finite-time blowup, so the induction covers $[0, \infty)$. Combining~\eqref{eq:mean-global}, \eqref{eq:initial-bounds}, \eqref{eq:initial-low}, and~\eqref{eq:ind-hyp} proves~\eqref{eq:main-bounds}, and Lemma~\ref{lem:mean-bounds} yields $\|u(t)\|_{H^1} \to 0$ when $\int_\Omega u(0) = 0$.
\end{proof}

\begin{remark}[Scope of the stability theorem]\label{rem:scope}
The exponential rate $d\sqrt{\nu}$ in~\eqref{eq:main-bounds} governs the nonzero streamwise modes, whereas the roll and streak evolve on the ordinary viscous timescale $\nu^{-1}$ with no restriction on their spatial profile. Because the comparison around the forcing-free mean is reset on every dyadic interval $[T, 2T]$, no permanent analyticity hypothesis is ever placed on the nonlinear perturbation.
\end{remark}

\section{Momentum response and matching bilinear obstructions}\label{sec:obstruction}

We now examine two structural features of~\eqref{eq:ns}: the exact response to a nonzero constant transverse momentum, and the sharp operator norm of the linearized streak-to-wave bilinear channel near a critical point of $\cos y$. For clarity, this section uses local notation independent of Sections~\ref{sec:commutator}--\ref{sec:induction}: in Section~\ref{subsec:momentum}, $a \in \R$ denotes a constant transverse velocity; in Sections~\ref{subsec:obs-indep}--\ref{subsec:obs-sync}, we fix $k = \alpha$, $l = \beta$, $\delta = \nu^{1/4}$, denote by $R = (R_2, R_3)$ a real divergence-free roll, and by $b \ge 0$ a time delay between the roll and the wave. Throughout this section, $0 < \nu \le 1$, $\|\cdot\| = \|\cdot\|_2$, and all constants depend only on $(\alpha, \beta)$.

\subsection{Momentum conservation and exact transverse-drift response}\label{subsec:momentum}

Because~\eqref{eq:ns} is in divergence form, $\int_\Omega u(t)$ is conserved in time. A nonzero constant in the first or third component alone trivially prevents $\|u(t)\|_2 \to 0$. For a nonzero constant transverse velocity $a \in \R$, consider the exact one-dimensional laminar solution with full velocity $(F(t, y), a, 0)$ and $F(0, y) = \cos y$. Equation~\eqref{eq:ns} reduces to the linear constant-coefficient equation
\[
  F_t + a F_y = \nu F_{yy} + \nu\cos y.
\]
Substituting $F(t, y) = \Rea(c(t)e^{iy})$ with $c(0) = 1$ yields
\begin{equation}\label{eq:exact-drift}
  c(t) = \frac{\nu}{\nu + ia} + \frac{ia}{\nu + ia}e^{-(\nu + ia)t}.
\end{equation}
Thus as $t \to \infty$, the limiting change in the background sinusoid has exact amplitude $|a|/\sqrt{\nu^2 + a^2}$. An initial-data hypothesis of order $O(\nu)$ cannot even force this shift to tend to zero as $\nu \downarrow 0$, and no positive exponent on $\nu$ removes the zero-momentum hypothesis for convergence to zero at fixed $\nu > 0$. Imposing $\int_\Omega u(0) = 0$ still permits every nonconstant streamwise mean compatible with incompressibility.

Furthermore, expanding~\eqref{eq:exact-drift} as $|a|/\nu \to 0$ at $t = \nu^{-1}$ gives
\[
  F(\nu^{-1}, y) - \cos y = (1 - e^{-1})\frac{a}{\nu}\sin y + O\bigl((a/\nu)^2\bigr)
\]
in every fixed Sobolev norm. Taking $|a| = c\,\nu^{3/2}$ produces a streak of size $O(c\sqrt{\nu})$ from initial data of $H^2$ norm $c\,\nu^{3/2}$. This explains why the factor $\nu^{-1}$ in front of $\|s(t)\|_{H^2}$ in~\eqref{eq:main-bounds} cannot be removed without restricting the transverse momentum: improving the sufficient $H^2$ threshold from $7/4$ to $3/2$ leaves this exact transient attainable.

\subsection{A sharp bilinear norm with independent time origins}\label{subsec:obs-indep}

Fix $k = \alpha > 1$, $l = \beta > 0$, and $\delta = \nu^{1/4}$. Write $D_j = k^2 + j^2 - \partial_y^2$ and $A_j = I - D_j^{-1}$ (for $j = 0$ and $j = l$). We work with complex single-mode waves $e^{ikx}$; taking real parts adds the orthogonal conjugate mode $-k$ and changes every norm only by fixed factors.

Let $R = (R_2, R_3) \in H^2(\T_{2\pi}\times\T_{2\pi/\beta})$ be any real divergence-free roll with zero spatial integral. Its linearized lift-up streak starting from zero initial streak is
\begin{equation}\label{eq:lift-up-streak}
  m(t) = e^{\nu t\Delta'}R, \qquad
  s_R(t) = \int_0^t e^{\nu(t-r)\Delta'}\bigl(S m_2(r)\bigr)\,dr,
\end{equation}
where the heat semigroups act diagonally on Fourier modes. For a passive linearized wave $w = e^{ikx}(0, 0, p(t, y))$ (exact since its divergence and vertical component vanish), let $p$ solve
\[
  p_t + (\nu D_0 + ikC)p = 0, \qquad p(0) = p_0.
\]
For any delay $b \ge 0$ of the wave relative to the roll, define $Q_b(t)$ by
\begin{equation}\label{eq:Qb-eq}
  (\partial_t + \nu D_l + ik C A_l)Q_b
  = 2ik\partial_y\bigl\{(\partial_z s_R)_l(b + t)\,p(t)\bigr\},
  \qquad Q_b(0) = 0,
\end{equation}
where $(\cdot)_l$ extracts the $e^{ilz}$ Fourier coefficient. Equation~\eqref{eq:Qb-eq} is precisely the streak contribution to $\Delta w_2$ in~\eqref{eq:q-eta-sys} projected to mode $(k, l)$, since $-\Delta(s_R\partial_x w_2) = 0$ and the pressure cross-term is $2\partial_y((\partial_z s_R)\partial_x w_3)$. The time shift $b \ge 0$ models estimating the streak independently of the wave's time origin; no such shift is present in the nonlinear initial value problem~\eqref{eq:ns}.

Let $I_\delta = \{y \in (-\pi, \pi) : \delta < y < 2\delta\}$. For $j \in \{0, 1, 2\}$, define the suprema over nonzero smooth inputs $(R, p_0)$:
\[
  N_j = \sup_{b \ge 0,\, R,\, p_0}
    \frac{\sup_{t\ge 0}\|Q_b(t)\|_2}{\|R\|_{H^2}\|p_0\|_{H^j_y}},
  \qquad
  N_j^{\mathrm{loc}} = \sup_{\substack{b \ge 0,\, R,\, p_0 \\ \supp p_0 \subset \overline{I_\delta}}}
    \frac{\sup_{t\ge 0}\|Q_b(t)\|_2}{\|R\|_{H^2}\|p_0\|_{H^j_y}}.
\]
(Restricting $\supp p_0$ to compact subsets of $I_\delta$ gives the same localized suprema.)

\begin{theorem}[Independent time origins]\label{thm:obs-indep}
There exist positive constants depending only on $(\alpha, \beta)$ such that for all sufficiently small $\nu > 0$,
\begin{equation}\label{eq:obs-indep-bounds}
  N_0 \asymp \delta^{-7} = \nu^{-7/4}, \qquad
  N_j^{\mathrm{loc}} \asymp \delta^{j - 7} = \nu^{-(7-j)/4} \quad (j = 0, 1, 2).
\end{equation}
If the streak itself is normalized in $L^\infty_t H^2$ in place of $\|R\|_{H^2}$, the corresponding localized norms are $\delta^{j - 3} = \nu^{-(3-j)/4}$ ($j = 0, 1, 2$).
\end{theorem}

In particular, measuring the passive wave in the undifferentiated wave energy $\|\partial_x\eta\| = k^2\|p\|$ yields the sharp cost $\nu^{-7/4}$, and even an $H^2$-normalized critical-layer input gives a $\nu^{-5/4}$ lower bound.

\begin{corollary}[Arbitrary intermediate spaces]\label{cor:obs-interm}
Suppose a proof uses any intermediate spaces $X_\nu, Y_\nu$ and constants $a_\nu, b_\nu, c_\nu > 0$ such that
\[
  \sup_{b\ge 0}\|s_R(b + \cdot)\|_{X_\nu} \le a_\nu\|R\|_{H^2}, \qquad
  \|p\|_{Y_\nu} \le b_\nu\|p_0\|_{H^j_y}, \qquad
  \sup_{t\ge 0}\|Q_b(t)\|_2 \le c_\nu\|s_R(b + \cdot)\|_{X_\nu}\|p\|_{Y_\nu}
\]
for all smooth inputs $(R, p_0)$ (even restricted to $\supp p_0 \subset \overline{I_\delta}$). Then
\[
  a_\nu b_\nu c_\nu \gtrsim \nu^{-(7-j)/4} \qquad (j = 0, 1, 2).
\]
\end{corollary}

\begin{proof}
This follows immediately by composing the three assumed inequalities and applying~\eqref{eq:obs-indep-bounds}. Extra intermediate factors multiply their respective costs.
\end{proof}

In particular, closing~\eqref{eq:Qb-eq} by requiring the product of an independent-time operator cost and a common initial-data size to be small cannot reach threshold exponent $1$ under any of the three normalizations $j \in \{0, 1, 2\}$. The quantifier in Corollary~\ref{cor:obs-interm} covers every estimate permitting independent time origins (including uniform restart estimates); by contrast, a time-weighted estimate tied to the common origin $t = 0$ need not obey the first inequality with the same cost.

\begin{proof}[Proof of Theorem~\ref{thm:obs-indep}]
\emph{Step 1: Linear energy estimate.}
For any flux $F$ and scalar source $G$, testing $(\partial_t + \nu D_l + ik C A_l)Q = \partial_y F + G$ against $A_l Q$ yields
\begin{equation}\label{eq:obs-energy}
  \sup_{[0, t]}\|Q\| \lesssim \|Q(0)\| + \nu^{-1/2}\|F\|_{L^2(0,t;L^2)} + \|G\|_{L^1(0,t;L^2)}.
\end{equation}
Indeed, $A_l \ge 1 - k^{-2} > 0$ commutes with $D_l$ and $\Rea(i C A_l Q, A_l Q) = 0$; integrating $\partial_y F$ by parts, absorbing half the viscous dissipation, and solving the resulting quadratic inequality for $\sup_{[0,t]}\|Q\|$ gives~\eqref{eq:obs-energy}. Smoothness and passage from smooth sources follow by iterating the heat integral in $C_t L^2$ on subintervals with $kt < 1/2$ (using $\|C A_l\|_{2\to 2} \le 1$).

\medskip\noindent\emph{Step 2: Passive decay and short-time persistence.}
We prove that the passive wave satisfies
\begin{equation}\label{eq:obs-passive-decay}
  \|p(t)\| \le K e^{-c\delta^2 t}\|p_0\|.
\end{equation}
For any real $\lambda$, the sublevel set $E_\lambda = \{y : |C(y) - \lambda| \le \delta^2\}$ is contained in a bounded number of intervals of length at most $K\delta$: on each monotone half-period, $|\cos y - \cos y'| = 2|\sin((y+y')/2)\sin((y-y')/2)| \gtrsim |y - y'|^2$ by concavity of $\sin$ on $[0, \pi]$. Enlarge $E_\lambda$ by distance $\delta$ to a set $\widetilde E_\lambda$, and define a real Lipschitz cutoff $\psi$ with $|\psi| \le 1$, $\psi = 0$ on $E_\lambda$, $\psi$ carrying the sign of $C - \lambda$ off $E_\lambda$, and $|\psi(y)| = \min(1, \operatorname{dist}(y, E_\lambda)/\delta)$ (taking the constant sign if $E_\lambda = \emptyset$). Thus $\|\psi'\|_\infty \le \delta^{-1}$. Given $\|v\| = 1$ and $f = (\nu D_0 + ik(C - \lambda))v$, the real test gives $\nu\|v'\|^2 \le \|f\|$. Since $|v|^2 \le 1$ at some point, integrating $(|v|^2)'$ shows that $\widetilde E_\lambda$ carries mass at most $K\delta(1 + \|v'\|)$. Taking the imaginary part of $(f, \psi v)$ (whose $(C - \lambda)\psi$ term is nonnegative everywhere and $\ge \delta^2$ off $\widetilde E_\lambda$) yields
\[
  1 \le K\bigl\{\delta(1 + \|v'\|) + \delta^{-2}(\|f\| + \nu\delta^{-1}\|v'\|)\bigr\}.
\]
If $\|f\| \le c\delta^2$, the right-hand side is $O(\delta + \sqrt{c} + c)$, a contradiction for small $c, \delta$. Hence $\|(\nu D_0 + ik(C - \lambda))^{-1}\|_{2\to 2} \le (c\delta^2)^{-1}$. To pass to the semigroup on $[0, L]$, multiply $p(t)$ by $\sin(\pi t/L)$ and extend periodically (vanishing endpoint traces eliminate boundary jumps); applying the resolvent bound to each time-Fourier mode and summing by Parseval gives $c\delta^2\|p(L)\| \le (\pi/L)\|p_0\|$ since $\|p(t)\|$ is nonincreasing. Choosing $L = 2\pi/(c\delta^2)$ and iterating proves~\eqref{eq:obs-passive-decay}.

Conversely, any fixed smooth $L^2$-normalized bump rescaled to $I_\delta$ satisfies $\|(\nu D_0 + ik(C - 1))p_0\| \lesssim \delta^2$, so the energy test on $p(t) - e^{-ikt}p_0$ gives
\begin{equation}\label{eq:obs-persist}
  \|p(t) - e^{-ikt}p_0\| \lesssim t\delta^2,
\end{equation}
confirming sharpness of the decay timescale $\delta^{-2}$ in~\eqref{eq:obs-passive-decay}.

\medskip\noindent\emph{Step 3: Upper bounds.}
The lift-up forcing $S m_2$ in~\eqref{eq:lift-up-streak} has zero mean (as the $z$-average of $m_2$ is constant in $y$) and $H^2$ norm at most $K\|R\|_{H^2}$. The spectral gap of $-\Delta'$ gives $\sup_{t\ge 0}\|s_R(t)\|_{H^2} \lesssim \nu^{-1}\|R\|_{H^2}$, and Fourier summation in $y$ gives $\|(\partial_z s_R)_l\|_{L^\infty_y} \lesssim \|s_R\|_{H^2}$. Combining~\eqref{eq:obs-energy} and~\eqref{eq:obs-passive-decay} therefore yields $\|Q_b(t)\| \lesssim \nu^{-1/2}\cdot\nu^{-1}\cdot\delta^{-1}\|R\|_{H^2}\|p_0\| = \delta^{-7}\|R\|_{H^2}\|p_0\|$. On $I_\delta$, integrating from the left endpoint and applying Cauchy--Schwarz iteratively yields $\|p_0\| \le \delta^j\|p_0^{(j)}\|$ for $j = 0, 1, 2$. This proves all upper bounds in~\eqref{eq:obs-indep-bounds} (and the streak-normalized bounds upon dropping the $\nu^{-1}$ lift-up factor).

\medskip\noindent\emph{Step 4: Matching lower bounds.}
Choose the divergence-free, zero-mean roll
\[
  R_2(y, z) = S\cos(lz), \qquad R_3(y, z) = -l^{-1} C\sin(lz).
\]
Using $S^2 = (1 - \cos(2y))/2$, formula~\eqref{eq:lift-up-streak} integrates explicitly to $s_R(t) = \nu^{-1} B(\nu t, y)\cos(lz)$, where
\[
  B(\theta, y) = \frac{1}{2}\int_0^\theta
    e^{-(1+l^2)u - l^2(\theta - u)}\bigl(1 - e^{-4(\theta - u)}\cos(2y)\bigr)\,du.
\]
Clearly $B(1, 0) > 0$, and all derivatives of $B$ through any fixed order are bounded on $1 \le \theta \le 2$. Set the delay to $b = \nu^{-1}$. Pick a nonzero real smooth compactly supported function on $(1, 2)$, differentiate it twice, and normalize the resulting profile $\phi$ so that $\int_1^2 |\phi(x)|^2\,dx = 2\pi$; two integrations by parts give $\int \phi = \int x\phi = 0$. Define $p_0(y) = \delta^{-1/2}\phi(y/\delta)$ extended by zero outside $I_\delta$, so $\|p_0\| = 1$ and $\|p_0\|_{H^j_y} \asymp \delta^{-j}$.

Setting $a_*(y) = il B(1, y)/2$, $g = 2ik\partial_y(a_* p_0)$, and $\cL = \nu D_l + ik C A_l$, we claim
\begin{equation}\label{eq:obs-g-approx}
  \|g\| \asymp \delta^{-1}, \qquad \|(\cL - ik)g\| \lesssim \delta.
\end{equation}
For the first estimate, rescaling to $(1, 2)$ sends $\delta\partial_y(a_*(\delta x)\phi(x))$ in $L^2$ to $a_*(0)\phi'(x) \ne 0$. For the second, diffusion contributes $K\nu\delta^{-3} = K\delta$, while $(C - 1)g$ contributes $K\delta^2\cdot\delta^{-1} = K\delta$. For the nonlocal inverse-Laplacian part $ik C D_l^{-1} g$, writing $p_0 = P'$ with a compactly supported primitive $P$ of $L^2$ norm $O(\delta)$ (using $\int p_0 = 0$) gives $\partial_y(a_* p_0) = (a_* P)'' - (a_*' P)'$, and both operators $D_l^{-1}\partial_y^j$ ($j = 1, 2$) have uniformly bounded Fourier symbols, yielding norm $O(\delta)$ and proving~\eqref{eq:obs-g-approx}.

Comparing $Q_b(t)$ with $Q^*(t) = \nu^{-1} t e^{-ikt} g$ on $0 \le t \le L = \epsilon\delta^{-2}$ ($0 < \epsilon < 1$), estimate~\eqref{eq:obs-persist} and the boundedness of $\partial_\theta B$ bound the residual flux in~\eqref{eq:Qb-eq} in $L^2$ by $K\nu^{-1}(t\delta^2 + \nu t)$, while~\eqref{eq:obs-g-approx} bounds the residual scalar source by $K\nu^{-1}t\delta$. Applying~\eqref{eq:obs-energy} at $t = L$ yields
\[
  \|Q_b(L) - Q^*(L)\| \le K(\epsilon^{3/2} + \epsilon^2)\delta^{-7}, \qquad
  \|Q^*(L)\| \ge c\epsilon\delta^{-7}.
\]
Fixing $\epsilon > 0$ sufficiently small and dividing by $\|R\|_{H^2}\|p_0\|_{H^j_y} \asymp \delta^{-j}$ completes the proof of~\eqref{eq:obs-indep-bounds} (and the streak-normalized bound, since $\sup_t\|s_R(t)\|_{H^2} \asymp \nu^{-1}$). Translating by $\pi$ and reversing the carrier phase gives the same estimates at the critical point $y = \pi$.
\end{proof}

\subsection{The critical layer with a common time origin}\label{subsec:obs-sync}

\begin{theorem}[Synchronized time origins]\label{thm:obs-sync}
Let $N_j^{\mathrm{sync}}$ denote the localized supremum $N_j^{\mathrm{loc}}$ of Theorem~\ref{thm:obs-indep} restricted to delay $b = 0$. Then for all sufficiently small $\nu > 0$,
\begin{equation}\label{eq:obs-sync-bounds}
  N_j^{\mathrm{sync}} \asymp \delta^{j - 4} = \nu^{-(4-j)/4} \qquad (j = 0, 1, 2).
\end{equation}
\end{theorem}

Thus synchronizing the roll and wave at $t = 0$ reduces the energy-normalized ($j = 0$) channel cost from $\nu^{-7/4}$ to $\nu^{-1}$. This statement applies specifically to the bilinear channel~\eqref{eq:Qb-eq} on the localized critical-layer class.

\begin{proof}
\emph{Step 1: Upper bounds.}
Normalize $\|R\|_{H^2} = \|p_0\| = 1$. At fixed $l$, Fourier summation gives $\|(m_2)_l(r)\|_\infty \lesssim 1$. On the $y$-circle, the heat semigroup $e^{v\partial_y^2}$ ($v > 0$) acts by periodic convolution with the Gaussian kernel $(4\pi v)^{-1/2}e^{-u^2/(4v)}$, whose first absolute moment is $O(\sqrt{v})$. Using $|S(y - u)| \le |S(y)| + |u|$ inside~\eqref{eq:lift-up-streak} gives
\[
  |(\partial_z s_R)_l(t, y)| \lesssim t\bigl(|S(y)| + \sqrt{\nu t}\bigr).
\]
Next we show that for $0 < c' < c/2$ (with $c$ from~\eqref{eq:obs-passive-decay}),
\[
  \|S p(t)\| \lesssim \delta e^{-c'\delta^2 t}.
\]
Indeed, multiplying the passive energy identity by $e^{2c'\delta^2 t}$ and using~\eqref{eq:obs-passive-decay} gives $\nu\int_0^\infty e^{2c'\delta^2 t}(\|p'\|^2 + \|p\|^2)\,dt \lesssim 1$. The weighted variable $S p$ obeys $(\partial_t + \nu D_0 + ikC)(S p) = -\nu(S'' p + 2S' p')$ with $\|S p_0\| \le 2\delta$. Applying~\eqref{eq:obs-passive-decay} via Duhamel's formula and Cauchy--Schwarz in time on the weighted convolution yields a source contribution of at most $K\delta^{-1}\sqrt{\nu} = K\delta$, proving the claim. Consequently, the flux in~\eqref{eq:Qb-eq} with $b = 0$ has $L^2_t L^2_y$ norm bounded by
\[
  K\bigl\|t(\delta + \sqrt{\nu t})e^{-c'\delta^2 t}\bigr\|_{L^2_t} \lesssim \delta^{-2}
\]
by scaling $s = \delta^2 t$. Applying~\eqref{eq:obs-energy} and $\|p_0\| \le \delta^j\|p_0^{(j)}\|$ proves the upper bounds in~\eqref{eq:obs-sync-bounds}.

\medskip\noindent\emph{Step 2: Matching lower bounds.}
Consider the divergence-free, mean-zero roll $R_2(y, z) = \cos(lz)$, $R_3 \equiv 0$, for which equation~\eqref{eq:lift-up-streak} gives the exact streak
\[
  s_R(t, y, z) = \nu^{-1} e^{-\nu l^2 t}(1 - e^{-\nu t}) S\cos(lz).
\]
With the same two-moment packet $p_0(y) = \delta^{-1/2}\phi(y/\delta)$ as in Theorem~\ref{thm:obs-indep}, set $g = 2ik(il/2)\partial_y(S p_0)$. Rescaling to $(1, 2)$ gives $\|g\| \asymp 1$ because $(x\phi(x))' \not\equiv 0$. We claim $\|(\cL - ik)g\| \lesssim \delta^2$: diffusion costs $K\nu\delta^{-2} = K\delta^2$ and $(C - 1)g$ costs $K\delta^2$; for the nonlocal term $ik C D_l^{-1}g$, the vanishing first moment $\int y p_0 = 0$ yields a compactly supported primitive of $y p_0$ of $L^2$ norm $O(\delta^2)$, while $\|(S - y)p_0\| = O(\delta^3)$, so the bounded multipliers $D_l^{-1}\partial_y^j$ ($j = 1, 2$) again give $O(\delta^2)$.

For $0 \le t \le L = \epsilon\delta^{-2}$, set $d_p(t) = p(t) - e^{-ikt}p_0$. Its forcing has norm $O(\delta^2)$ and is supported in $I_\delta$, so multiplying that forcing by $S$ costs $O(\delta^3)$. Its energy identity and~\eqref{eq:obs-persist} yield $\sqrt{\nu}\|d_p'\|_{L^2(0,t;L^2)} \lesssim t\delta^2$. The commutator $-\nu(S'' d_p + 2S' d_p')$ in the equation for $S d_p$ therefore costs in $L^1(0, t; L^2)$ at most $K(\sqrt{\nu t}\,t\delta^2 + \nu t^2\delta^2) \lesssim t\delta^3$, whence $L^2$-contraction gives $\|S d_p(t)\| \lesssim t\delta^3$. Meanwhile, the scalar streak coefficient $\nu^{-1} e^{-\nu l^2 t}(1 - e^{-\nu t})$ differs from $t$ by at most $K\nu t^2$. Comparing $Q_0(t)$ with $Q^*(t) = \frac{1}{2}t^2 e^{-ikt} g$, the flux discrepancy is bounded by $K(t^2\delta^3 + \nu t^2\delta)$ and the scalar source discrepancy by $K t^2\delta^2$. By~\eqref{eq:obs-energy},
\[
  \|Q_0(L) - Q^*(L)\| \le K(\epsilon^{5/2} + \epsilon^3)\delta^{-4}, \qquad
  \|Q^*(L)\| \ge c\epsilon^2\delta^{-4}.
\]
Fixing $\epsilon > 0$ sufficiently small and dividing by $\|p_0\|_{H^j_y} \asymp \delta^{-j}$ proves~\eqref{eq:obs-sync-bounds}.
\end{proof}

\begin{remark}[Comparison of bilinear exponents and nonlinear scope]\label{rem:obs-summary}
The sharp localized bilinear operator norms established in Theorems~\ref{thm:obs-indep} and~\ref{thm:obs-sync} are summarized below:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Initial wave normalization & Independent time origins ($N_j^{\mathrm{loc}}$) & Synchronized origins ($N_j^{\mathrm{sync}}$) \\
\midrule
$L^2$ ($j = 0$) & $\nu^{-7/4}$ & $\nu^{-1}$ \\
$H^1$ ($j = 1$) & $\nu^{-3/2}$ & $\nu^{-3/4}$ \\
$H^2$ ($j = 2$) & $\nu^{-5/4}$ & $\nu^{-1/2}$ \\
\bottomrule
\end{tabular}
\end{center}
These bounds quantify why substituting a late streak maximum uniformly into early wave times loses a factor $\nu^{-3/4}$ in the streak-to-wave channel. Neither estimate controls all nonlinear interactions at exponent $1$, and neither yields a lower bound on the true nonlinear transition threshold of~\eqref{eq:ns}.
\end{remark}

\paragraph{Deterministic algebraic verification.}
The accompanying script \texttt{verify.py} (Python standard library only, using exact integer and rational arithmetic) checks the finite-dimensional algebraic identities and exponent margins from Sections~\ref{sec:commutator}--\ref{sec:obstruction}: the Jacobi positive-commutator quadratic form~\eqref{eq:jacobi-form}, hyperbolic strip and complex-contour identities, second-order Fourier operator identities for Lemma~\ref{lem:coupling-noloss}, solenoidal wave-streak pressure/curl algebra~\eqref{eq:Qs-Hs} and critical-layer cancellation, compactly supported two-moment polynomial packets and exact drift responses~\eqref{eq:exact-drift}, passive flow commutator weights and fixed-contour absorption~\eqref{eq:transport-factor}, moving-to-fixed norm conversion~\eqref{eq:entry-conversion}, viscosity exponent endpoints across Sections~\ref{sec:early}--\ref{sec:obstruction}, and all six nonlinear induction margins of Section~\ref{sec:induction}. These finite checks support the algebraic steps and do not replace the analytic proofs above.

\section*{Author Contributions and Use of AI}
\addcontentsline{toc}{section}{Author Contributions and Use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}